\documentclass[11pt]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{tikz}
\usepackage{aliascnt}
\usepackage[colorlinks=true]{hyperref}
\definecolor{linkred}{rgb}{0.75,0,0.25}
\definecolor{refgreen}{cmyk}{0.64,0,0.95,0.4}
\hypersetup{linkcolor=refgreen,citecolor=linkred,urlcolor=linkred,pdftitle={Separating Nondeterministic Time from Deterministic Space},pdfauthor={Charlie Cruz},pdfsubject={Computational Complexity},pdfkeywords={nondeterministic time, deterministic space, time-space tradeoffs, simulating time by space, multitape Turing machine, counting complexity, Exponential Time Hypothesis, formal verification}}
\usepackage[capitalise,nameinlink]{cleveref}

\theoremstyle{definition}
\newtheorem{theorem}{Theorem}[section]
\newaliascnt{lemma}{theorem}\newtheorem{lemma}[lemma]{Lemma}\aliascntresetthe{lemma}
\newaliascnt{proposition}{theorem}\newtheorem{proposition}[proposition]{Proposition}\aliascntresetthe{proposition}
\newaliascnt{corollary}{theorem}\newtheorem{corollary}[corollary]{Corollary}\aliascntresetthe{corollary}
\newaliascnt{definition}{theorem}\newtheorem{definition}[definition]{Definition}\aliascntresetthe{definition}
\theoremstyle{remark}
\newaliascnt{remark}{theorem}\newtheorem{remark}[remark]{Remark}\aliascntresetthe{remark}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{Definition}{Definitions}
\crefname{remark}{Remark}{Remarks}
\crefname{appendix}{Appendix}{Appendices}

\newcommand{\NTIME}{\mathsf{NTIME}}
\newcommand{\TIME}{\mathsf{TIME}}
\newcommand{\DSPACE}{\mathsf{DSPACE}}
\newcommand{\NSPACE}{\mathsf{NSPACE}}
\newcommand{\ATIME}{\mathsf{ATIME}}
\newcommand{\BPTIME}{\mathsf{BPTIME}}
\newcommand{\PPTIME}{\mathsf{PPTIME}}
\newcommand{\ParTIME}{\oplus\mathsf{TIME}}
\newcommand{\ModTIME}{\mathsf{Mod}_r\mathsf{TIME}}
\newcommand{\CeqTIME}{\mathsf{C}_{=}\mathsf{TIME}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}

\newcommand{\acc}{\mathrm{acc}}
\newcommand{\run}{\mathrm{run}}
\newcommand{\row}{\mathrm{row}}
\newcommand{\col}{\mathrm{col}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\out}{\mathrm{out}}
\newcommand{\inn}{\mathrm{in}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\Nup}{N^{\uparrow}}
\newcommand{\Ndown}{N^{\downarrow}}

\crefname{equation}{}{}
\makeatletter\@beginparpenalty=0 \@endparpenalty=0 \makeatother

\title{Separating Nondeterministic Time\\ from Deterministic Space}
\author{Charlie Cruz\thanks{Rice University: \texttt{cjh16@rice.edu}.}}
\date{\vspace{-2em}}

\begin{document}
\maketitle

\begin{abstract}
We show that every nondeterministic multitape Turing machine running in time $t(n)\ge n$ can be simulated deterministically in space $O(t/\sqrt{\log t})$. By the space hierarchy theorem, $\NTIME[n]\subsetneq\DSPACE[n]$.
Hopcroft, Paul and Valiant simulated deterministic time $t$ in space $O(t/\log t)$ by recomputing intermediate configurations when needed. For nondeterministic machines this fails, because a second run may make different choices. Instead, we recompute counts of computations as values of sparse networks. From the grid recursion behind Anthropic's refutation of the Exponential Time Hypothesis and new signed decompositions based on walks on the Boolean cube, we build an integer formula for each value and evaluate it depth first, one bit at a time. Because every bit of the count is available, the same space bound holds for unbounded-error probabilistic time, giving $\PPTIME[n]\subsetneq\DSPACE[n]$. Pushing our counting method to space $t/\log t$ would count the satisfying assignments of $3$-CNF formulas faster than any known algorithm. All proofs are formally verified in Lean.
\end{abstract}

\section{Introduction}

How much memory does a computation really need? A central goal of complexity theory is to understand how time and space relate to each other. A nondeterministic machine running in time $t$ can be simulated deterministically in space $t$ by trying its choice sequences one after another and reusing the space. For deterministic machines one can do much better. Hopcroft, Paul and Valiant simulated time $t$ in space $O(t/\log t)$~\cite{HPV77}, and Williams, using the tree evaluation algorithm of Cook and Mertz~\cite{CM24}, improved this to $O(\sqrt{t\log t}\,)$~\cite{Wil25}. Both simulations save space the same way, by recomputing intermediate results instead of storing them.

For nondeterministic machines, recomputation raises a consistency problem. As Hopcroft, Paul and Valiant observed, a computation that is run again may make different choices, and then the two runs need not fit together~\cite[\S2]{HPV75}. They asked whether $\NTIME[t\log t]\subseteq\NSPACE[t]$, and Santhanam later studied whether $\NTIME[t]=\NSPACE[t]$ for constructible $t$~\cite{San01}.

Paterson simulated nondeterministic time $t\ge n^2$ in deterministic space $O(\sqrt t)$ for single-tape machines~\cite{Pat72}. For multitape machines, we know of no $o(t)$-space simulation of nondeterministic time $t$ predating the recent refutations of the Exponential Time Hypothesis. We show that the algebraic decompositions behind those refutations give deterministic space $O(t/\sqrt{\log t})$.

\begin{theorem}\label{thm:main}
\postdisplaypenalty=10000
For every function $t(n)\ge n$,
\[
\NTIME[t]\subseteq\DSPACE\bigl[t/\sqrt{\log t}\,\bigr].
\]
The simulating machine runs in time $2^{O(t/\sqrt{\log t})}$, and $t$ need not be constructible.
\end{theorem}

Although $\mathsf{PSPACE}$ is widely believed to contain problems outside $\mathsf P$, and even outside $\mathsf{NP}$, neither separation is known. Finer separations follow from space-efficient simulations: Hopcroft, Paul and Valiant's simulation yields linear-space problems that deterministic multitape machines cannot solve in time $o(n\log n)$, and Williams's simulation improves this lower bound to $n^{2-\varepsilon}$ for every $\varepsilon>0$. By contrast, earlier separations relating nondeterministic time and small space restricted time and space simultaneously, as in $\NTIME[n]\not\subseteq\mathsf{DTISP}[n^c,n^{o(1)}]$ for some $c>1$~\cite{vM06}; to our knowledge, no linear-space problem was previously known to require superlinear nondeterministic time. Combined with the space hierarchy theorem, \cref{thm:main} gives one.

\begin{corollary}\label{cor:sep}\leavevmode
\begin{enumerate}[label=(\roman*)]
\item $\NTIME[n]\subsetneq\DSPACE[n]$. More generally, $\NTIME[t]\subsetneq\DSPACE[t]\subseteq\NSPACE[t]$ for every space-constructible $t(n)\ge n$.
\item $\NTIME[t\sqrt{\log t}\,]\subseteq\DSPACE[t]$ for every $t(n)\ge n$.
\item There is a language $\mathcal L\in\DSPACE[n]$ such that every nondeterministic machine deciding $\mathcal L$ or its complement takes, for some $c>0$, at least $c\,n\sqrt{\log n}$ steps on some input of every large length $n$.
\item The same holds for unbounded-error probabilistic time: $\PPTIME[t]\subsetneq\DSPACE[t]$ for every space-constructible $t(n)\ge n$, so $\PPTIME[n]\subsetneq\DSPACE[n]$ and $\BPTIME[n]\subsetneq\DSPACE[n]$, and (iii) holds for probabilistic machines that decide $\mathcal L$ or its complement with unbounded error.
\end{enumerate}
\end{corollary}

Part~(i) settles the question Santhanam studied in the negative. Combined with the theorem of Paul, Pippenger, Szemer\'edi and Trotter that $\TIME[n]\subsetneq\NTIME[n]$~\cite{PPST83}, it makes both inclusions in $\TIME[n]\subseteq\NTIME[n]\subseteq\DSPACE[n]$ strict. Part~(ii) makes partial progress on the question of Hopcroft, Paul and Valiant, obtaining their inclusion with $\sqrt{\log t}$ in place of $\log t$ and with deterministic space in place of nondeterministic space. Part~(iii) is a lower bound proved by an algorithm, much as Hopcroft, Paul and Valiant's simulation separated deterministic time from space~\cite{HPV77}.

To prove \cref{thm:main}, we count the accepting choice strings. Suppose two groups of time intervals share some boundary data $\theta$ (the states, head positions and tape contents that pass between them). If $A(\theta)$ and $B(\theta)$ count the local choice strings on the two sides that are consistent with $\theta$, then
\[
\sum_\theta A(\theta)\,B(\theta)
\]
counts the compatible pairs. Each factor depends on $\theta$ alone, so it can be recomputed whenever it is needed, and the two sides always fit together.

Because $\theta$ can be as long as the computation, storing the index of such a sum takes linear space. To shorten these indices, we use the counting algorithms behind two recent refutations~\cite{Ope26,Ant26} of the Exponential Time Hypothesis, the conjecture that $3$-SAT on $n$ variables needs time $2^{\Omega(n)}$~\cite{IP01}. These algorithms count the satisfying assignments of a $3$-CNF formula with $m$ clauses in time $2^{O(m/\sqrt{\log m})}$~\cite[App.~D.2]{Ope26} and~\cite[Main Theorem]{Ant26}; before them, no $2^{o(m)}$ algorithm was known.

To apply these algorithms to a computation, one must first encode it. Standard reductions encode a computation of length $t$ as a formula of size $O(t\log t)$~\cite{PF79,Coo88}, at which size the bound $2^{O(t\sqrt{\log t})}$ is worse than trying all $2^t$ choice strings. The blocking of Hopcroft, Paul and Valiant uses only $O(t)$ variables, but its constraints have arity $\Theta(\log t)$, and the resulting network is too large to store in space $o(t)$. We therefore need a counting algorithm that reads the network through local queries and computes each bit of its value in space $O(t/\sqrt{\log t})$; \cref{thm:transfer} reduces \cref{thm:main} to this task.

We build such an algorithm from the grid recursion of Anthropic~\cite{Ant26}, replacing its algebraic decompositions with new signed decompositions and tracking progress with a quadratic potential also studied by Zhuang~\cite{Zhu26}. Evaluating the resulting integer formula depth first gives the space bound. The $\sqrt{\log t}$ saving comes from roughly $\log\log t$ merges, each of which halves the potential. Because the simulator can compute any bit of the exact count, it handles unbounded-error probabilistic computation as well, which places $\PPTIME[t]$ and $\BPTIME[t]$ in $\DSPACE[t/\sqrt{\log t}\,]$ (\cref{thm:counting-classes}) and gives part~(iv) of \cref{cor:sep}.

\subsection{Overview of the proof}\label{sec:overview}

Using the tape blocking of Hopcroft, Paul and Valiant, we first turn a nondeterministic computation of length $t$ into a sparse counting problem. We split the $t$ steps into intervals of roughly $\log t$ steps and each tape into blocks of the same length. Each head moves by at most one block per interval, so a head schedule recording these moves takes $O(t/\log t)$ bits and determines which blocks each interval visits. For a fixed schedule, we introduce a Boolean variable for every bit of state, head offset and tape content an interval leaves behind, and place on each interval a constraint counting the consistent local choice strings (with the last interval requiring acceptance). Since a tape block stays unchanged between visits, each variable meets at most two constraints; taking constraints as vertices and variables as edges yields a network $G$ of size $s=O(t)$. Its value $Z(G)$, the sum over edge assignments of the product of constraints, counts the accepting choice strings following the schedule; the simulator loops over all schedules and accepts when some $Z(G)>0$.

It remains to compute any bit of $Z(G)$ in space $O(s/\sqrt{\log s})$. We write $Z(G)$ as an integer formula of sums and products indexed by bit strings. By the depth-first evaluation principle of Borodin~\cite{Bor77} and Lokshtanov and Nederlof~\cite{LN10}, any bit of such a formula can be computed column by column in space proportional to the cost of a root-to-leaf path (\cref{def:formula,lem:formula}). Summing over all $O(s)$ edge bits directly uses linear space, so we want root-to-leaf path cost $O(s/\sqrt{\log s})$.

We shorten the indices by repeatedly merging nodes in a grid. As in Williams's $2$-CSP algorithm~\cite{Wil05}, we group the vertices of $G$ into $q$ nodes ($s^{1/6}<q\le s^{1/3}$), named by $h_*=\log q$ bits (a power of two). Each pair shares its crossing edge bits and each node carries a table on its incident strings, forming a clique in Anthropic's terminology. Viewing the two halves of each name as row and column puts the nodes on a $\sqrt q\times\sqrt q$ grid, so we can merge every row or every column into one node, leaving $\sqrt q=2^{h_*/2}$ nodes with half-length names.

In a row merge, pairs inside one row become internal to their merged node and vertical pairs pass unchanged between merged rows; a column merge does the reverse. Diagonal pairs, differing in both row and column, cross both cuts. Two rows and two columns form a rectangle with upper corners $x,y$ and lower corners $u,v$ (\cref{fig:grid}). Giving each corner a copy of its diagonal string (named by the same letter) turns diagonal consistency into the crossing $[x=v][y=u]$. For $b$-bit diagonals, both cross the row cut between $(x,y)$ and $(u,v)$ and the column cut between $(x,u)$ and $(y,v)$, sending $2b$ bits across each and $4b$ across both. Since a merge may pick the cheaper orientation, we only need pieces whose row-cut and column-cut costs have a small sum.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=0.5cm,y=0.5cm,
  pt/.style={circle,fill=gray,inner sep=0pt,minimum size=2.6pt},
  cpt/.style={circle,fill,inner sep=0pt,minimum size=4pt}]
\begin{scope}
\foreach \i in {0,...,3} \fill[gray!15,rounded corners=3pt] (-0.35,-\i-0.3) rectangle (3.35,-\i+0.3);
\foreach \i in {0,...,3} \foreach \j in {0,...,3} \node[pt] at (\j,-\i) {};
\draw[thick] (1,0)--(3,-2); \draw[thick] (3,0)--(1,-2);
\foreach \p/\c/\a in {x/{(1,0)}/above left,y/{(3,0)}/above right,u/{(1,-2)}/below left,v/{(3,-2)}/below right} \node[cpt,label={[inner sep=0.5pt,font=\small]\a:$\p$}] at \c {};
\draw[gray,thick,dotted] (-0.6,-0.5)--(3.6,-0.5) node[right,black,font=\footnotesize] {row cut};
\node at (1.5,-4.2) {(a)};
\end{scope}
\begin{scope}[xshift=4.2cm]
\foreach \j in {0,...,3} \fill[gray!15,rounded corners=3pt] (\j-0.3,0.35) rectangle (\j+0.3,-3.35);
\foreach \i in {0,...,3} \foreach \j in {0,...,3} \node[pt] at (\j,-\i) {};
\draw[thick] (1,0)--(3,-2); \draw[thick] (3,0)--(1,-2);
\foreach \p/\c/\a in {x/{(1,0)}/above left,y/{(3,0)}/above right,u/{(1,-2)}/below left,v/{(3,-2)}/below right} \node[cpt,label={[inner sep=0.5pt,font=\small]\a:$\p$}] at \c {};
\draw[gray,thick,dotted] (1.5,-3.6)--(1.5,0.6) node[above,black,font=\footnotesize] {column cut};
\node at (1.5,-4.2) {(b)};
\end{scope}
\begin{scope}[xshift=8.3cm,yshift=-0.3cm]
\foreach \dx/\kind in {0/0,4.6/1,9.2/2}{
\begin{scope}[xshift=\dx*0.5cm]
\draw[gray!40] (0,0)--(2,0)--(2,-2)--(0,-2)--cycle;
\ifnum\kind=0 \draw[thick] (0,0)--(2,-2); \draw[thick] (2,0)--(0,-2);
\else\ifnum\kind=1 \draw[thick] (0,0)--(0,-2); \draw[thick] (2,0)--(2,-2);
\else \draw[thick,densely dashed] (0,0)--node[above,font=\scriptsize,inner sep=1pt]{$\varepsilon$}(2,0); \draw[thick,densely dashed] (0,-2)--node[below,font=\scriptsize,inner sep=1pt]{$\varepsilon$}(2,-2);
\fi\fi
\foreach \p/\c/\a in {x/{(0,0)}/above,y/{(2,0)}/above,u/{(0,-2)}/below,v/{(2,-2)}/below} \node[cpt,label={[inner sep=0.5pt,font=\scriptsize]\a:$\p$}] at \c {};
\end{scope}}
\node at (3.3,-1) {$=$};
\node at (7.9,-1) {$-$};
\node at (6.6,-3.6) {(c)};
\end{scope}
\end{tikzpicture}
\caption{(a) A row merge turns each row (shaded) into one node, and both diagonals of the rectangle $x,y,u,v$ cross the row cut separating its upper and lower rows. (b) A column merge turns each column into one node, and both diagonals cross the column cut separating its left and right columns. (c) The one-bit identity~\eqref{eq:onebit}: the crossing equals the vertical equality term $[x=u][y=v]$ (solid, free at the column cut) minus the horizontal antisymmetric term $\varepsilon(x,y)\,\varepsilon(u,v)$ (dashed, free at the row cut).}
\label{fig:grid}
\end{figure}

Over the integers, signs halve this cost. The one-bit crossing splits as
\begin{equation}\label{eq:onebit}
[x=v][y=u]=[x=u][y=v]-\varepsilon(x,y)\,\varepsilon(u,v),
\end{equation}
where $\varepsilon(0,1)=1$, $\varepsilon(1,0)=-1$ and $\varepsilon$ vanishes on equal bits. The first term splits into one factor per column and is free at the column cut; the second splits into one factor per row and is free at the row cut, so each sends two bits across one cut and none across the other. At $(x,y,u,v)=(0,1,0,1)$ both diagonals disagree, yet both terms equal $1$ and cancel to $0$. Without subtraction no cancellation occurs, and \cref{prop:boolean} shows that OR/AND pieces save nothing.

Applying~\eqref{eq:onebit} coordinatewise to $b$-bit strings yields $2^b$ terms, too many to sum over; we need polynomially many pieces that trade the two cuts even when earlier merges leave unequal diagonals. Anthropic built equal-width pieces from polynomial operators~\cite[Appendix~B]{Ant26}; we handle arbitrary shapes using walks on the Boolean cube. A $b$-bit string becomes a label (a pair of integer partitions) of weight $b(b+1)/2$, and any label of weight $W$ has a code of $O(\sqrt W)$ bits (\cref{sec:labelcodes}). For diagonals of total weight $H$, we expand the crossing into signed pieces $\Pi_k$ indexed by even grades $|k|\le2H$ (\cref{lem:atone}). Each piece passes both diagonals through a single shared cut message, using signed two-step cube walks whose cancellations enforce equal types on the diagonals (\cref{lem:test}). The grade $k$ bounds the message weight by
\[
H+k/2\quad\text{across rows},\qquad H-k/2\quad\text{across columns}
\]
(\cref{cor:cuts}).

Both budgets still sum to $2H$, twice the total weight of the two diagonals, yet each piece sends one message per rectangle instead of two labels. By Cauchy--Schwarz, $N$ codes of total weight $W$ take $O(\sqrt{NW})$ bits, so halving the number of codes saves $\sqrt2$. Across the clique we track the potential $\Phi=(q-1)^2\sum_{\{u,v\}}a_{uv}$ (with pair budgets $a_{uv}$), so $\sqrt\Phi$ bounds all $\binom q2$ code lengths up to a constant factor. Two merged rows share $\sqrt q$ vertical labels and one message for each of their $\binom{\sqrt q}{2}$ rectangles, roughly $q/2$ items instead of $q$. Packing them into one label scales weights by roughly $q/2$, while $(q-1)^2$ shrinks by roughly $q$ to $(\sqrt q-1)^2$. Across both orientations each side pair survives once and each rectangle's budgets sum to $2H$, yielding the inequality of \cref{lem:energy}:
\[
\Phi_\row+\Phi_\col\le\Phi.
\]

The initial clique starts with $\Phi=O(s^2)$ and name length $h_*=\Theta(\log s)$ (\cref{lem:top}). At each merge, picking the orientation of smaller potential halves both $\Phi$ and $h$ with no constant-factor loss, so $\Phi/h$ never grows. After $\log h_*$ merges two nodes remain, sharing one label of weight $O(s^2/h_*)=O(s^2/\log s)$ and code length $O(s/\sqrt{\log s})$.

As in Anthropic's algorithm~\cite[Algorithm~1]{Ant26}, no clique is ever stored; the formula queries $G$ locally and recomputes each merged table entry on demand. A root-to-leaf path picks pieces on the way down, sums over the final label at the bottom, and climbs back through one table entry per level. Setting $F=s/\sqrt{h_*}=\Theta(s/\sqrt{\log s})$, we spend $o(F)$ bits on downward choices (since $q\le s^{1/3}$ limits the rectangles) and $O(F)$ bits on the final label. Each merged entry sums only over one row or column, so upward indices at parent name lengths $h=2,4,8,\dots$ shrink as $O(F/2),O(F/4),O(F/8),\dots$, totaling $O(F)$ bits (\cref{lem:paths}).

\Cref{sec:networks} reduces the simulation to counting. \Cref{sec:formulas,sec:labels,sec:pieces,sec:halving} give a self-contained proof of the counting theorem, resting on formula evaluation (\cref{lem:formula}), piece factorization (\cref{cor:cuts}), potential halving (\cref{lem:energy,lem:merge}) and the path bound (\cref{lem:paths}). \Cref{sec:consequences,sec:discussion} cover the counting-class consequences and limits of the method.

\subsection{Contributions and related work}

The tape blocking is that of Hopcroft, Paul and Valiant~\cite{HPV77}, and from Anthropic~\cite{Ant26} we adopt the node grid, per-term orientation choice, and integer-graded crossing pieces. We arrived independently at name-length halving and the potential invariant of \cref{sec:halving}; Zhuang~\cite{Zhu26} develops related ideas, including a quadratic potential and pieces built from~\eqref{eq:onebit}.

Unlike Anthropic's equal-width recursion, ours handles crossings of arbitrary shape using the cube walks of \cref{lem:test}. Unlike OpenAI's algorithm~\cite[App.~D.4.7]{Ope26}, which uses polynomial space for interpolation data, our recursion runs in space $O(s/\sqrt{\log s})$.

Concurrently and independently, Rain Yang found a similar result while working with Toniann Pitassi on extending Williams's low-space simulation~\cite{Wil25} to nondeterministic time. Using ideas from OpenAI's refutation and the assistance of Claude Opus~5.5, Yang obtained a proof that $\NTIME[t]$ is contained in $\DSPACE\bigl[t(\log\log t)^2/\sqrt{\log t}\,\bigr]$ (personal communication). Sam McGuire independently found the bound $t/\sqrt{\log t}$ of \cref{thm:main} (personal communication); for time-constructible $t\ge n$, his note~\cite{McG26a} simulates nondeterministic and bounded-error probabilistic time $t$ in deterministic time $2^{O(t/\sqrt{\log t})}$. Strassle and Subercaseaux~\cite{SS26} also simulated $\NTIME[t]$ in deterministic time $2^{O(t/\sqrt{\log t})}$ (and $2^{O(t\log\log t/\sqrt{\log t})}$ directly from~\cite{Ope26,Ant26}) via circuit-CSP generalizations of Cook--Levin.

\subsection{Formal verification}\label{sec:lean}

The proof in this paper is formally verified in Lean~4~\cite{dMU21} (v4.36.0-rc2), using Mathlib~\cite{Mat20}, CSLib~\cite{CSL} and CSLib Frontier~\cite{CSF}; the development is available at \url{https://github.com/SeniorMars/ntime.dspace} and follows the paper section by section. It proves \cref{thm:main,thm:counting-classes} for every $t(n)\ge n$, \cref{cor:sep,cor:3sat}, \cref{prop:boolean,prop:barrier}, \cref{rem:relativize} and the implications of \cref{sec:discussion}, with only Lean's standard axioms. The machine model is the multitape Turing machine of CSLib and CSLib Frontier, whose binary input sits on a read-only tape and whose space is the number of work-tape cells visited.

Comparator~\cite{Cmp} checks that the proved statements of \cref{thm:main}, \cref{cor:sep}~(i)--(iii) and the bounds for $\PPTIME$ and $\BPTIME$ match standalone challenge statements we wrote purely against CSLib Frontier, using no nonstandard axioms.

\section{Networks and nondeterministic time}\label{sec:networks}

\subsection{Networks}\label{sec:prelims}

Throughout, machines are multitape Turing machines with a read-only input tape and $d$ work tapes, space is measured by the number of work cells visited, and $\TIME$, $\DSPACE$, $\NTIME$ and $\NSPACE$ are the usual deterministic and nondeterministic time and space classes~\cite{AB09}. Following Arora and Barak, a nondeterministic machine has two transition functions, which may agree, and applies one of them at each step until it halts; any nondeterministic machine takes this form with a constant-factor slowdown. A computation is the sequence of choices up to the halting step, so a step at which the two functions agree still branches into two distinct computations. The machine decides a language if all its computations halt and an input belongs to the language exactly when some computation on it accepts.

A choice string $w\in\{0,1\}^T$ specifies the first $T$ steps of a computation: bit $w_j$ picks the transition function at step $j$, and bits after the machine halts are ignored. A function $S$ is space-constructible if $S(n)$ can be computed from $1^n$ in space $O(S(n))$. Logarithms are to base $2$, and $[\mathcal P]$ is $1$ if $\mathcal P$ holds and $0$ otherwise.

We count accepting computations as solutions of sparse constraint systems, written as networks. A network is a finite graph $G$, possibly with parallel edges but without loops, with a function $f_v\colon\{0,1\}^{\delta(v)}\to\Z$ at every vertex $v$; here $\delta(v)$, the ports of $v$, is the ordered list of edges at $v$. The value of $G$ is
\[
Z(G)=\sum_{x\in\{0,1\}^{E(G)}}\ \prod_{v\in V(G)}f_v(x|_{\delta(v)}).
\]
The edges are Boolean variables, and the vertices are constraints on the variables they touch; a vertex without edges contributes the constant $f_v$. In the language of Cai, Lu and Xia, $G$ is a signature grid over the Boolean domain and $Z(G)$ is its Holant value~\cite{CLX09}.

Every constraint system in which each variable occurs in one or two constraints can be represented as a network with the same value. A variable in two constraints becomes an edge between them, and a variable in one becomes an edge to a new vertex whose function is~$1$. A variable in no constraint can be removed, at the price of a factor of $2$ in the count.

A computation gives a network with $O(t)$ edges, too many to store in sublinear space, so the algorithm asks only local questions about it.

\begin{definition}\label{def:access}
A family of networks has \emph{logspace access at size $s$} if, with constants uniform across the family:
\begin{enumerate}[label=(\alph*)]
\item every network $G$ in the family has a description of length $s^{O(1)}$, at most $O(s)$ edges, $s^{O(1)}$ vertices, maximum degree $O(\log s)$ and vertex functions with values in $\{0,\dots,s^{O(1)}\}$; and
\item its vertex and edge names form subsets of $\{1,\dots,s^{O(1)}\}$ whose membership, incidences, port orders and vertex-function values are computable in space $O(\log s)$ and time $s^{O(1)}$, given read-only access to the description of $G$.
\end{enumerate}
\end{definition}

Logspace access is an implicit representation, related to the succinct representations of Galperin and Wigderson~\cite{GW83} and Wagner~\cite{Wag86}. Both an argument $x|_{\delta(v)}$ of a vertex function and its value take $O(\log s)$ bits, so they fit in the workspace. Since $G$ has $O(s)$ edges and $s^{O(1)}$ vertices with polynomially bounded values, $0\le Z(G)<2^{s^{O(1)}}$.

\subsection{Blocked computations as networks}

Once the heads' movements between blocks are fixed, the blocking of Hopcroft, Paul and Valiant turns a computation into a network. Consider a nondeterministic machine $\mathcal M$ with $d$ work tapes, an input $x$ and an integer $t\ge\max(|x|,4)$, and set
\[
\beta=\lceil\log t\rceil,\qquad J=\lceil t/\beta\rceil,\qquad\bar t=J\beta,
\]
so that $t\le\bar t<2t$. We divide the first $\bar t$ steps into $J$ intervals of $\beta$ steps, and partition each tape into blocks of $\beta$ cells. A head schedule $\pi\in\{-1,0,1\}^{(d+1)\times J}$ records whether each head ends each interval one block left of where it started, in the same block, or one block right. It has $O(t/\log t)$ bits, and every choice string of length $\bar t$ follows exactly one schedule. The schedule plays the part of the computation graph of a block-respecting machine in the simulations of Hopcroft, Paul and Valiant and of Williams, who likewise enumerate its short encodings~\cite{HPV77,Wil25}.

Besides acceptance, the simulator tests whether any computation is still running at step $\bar t$, so it can find a sufficient time bound without computing $t(n)$. The counting classes of \cref{sec:consequences} require both choice-string counts and exact computation counts: padding a halted branch of length $t'$ by the remaining $\bar t-t'$ bits multiplies its contribution by $2^{\bar t-t'}$, which preserves positivity (for $\NTIME$) and weights each halted branch by its probability (for $\PPTIME$) but alters parities, residues and exact differences (for $\ParTIME$, $\ModTIME$ and $\CeqTIME$). We therefore build networks for both counts.

\begin{lemma}\label{lem:block}
For every input $x$, every $t\ge\max(|x|,4)$, every schedule $\pi$ and every condition $\kappa\in\{\acc,\run\}$ there is a network $G=G^\kappa_{x,t,\pi}$ with the following properties, with constants depending only on $\mathcal M$.
\begin{enumerate}[label=(\alph*)]
\item $G$ has $O(t)$ edges and vertices, degree $O(\log t)$ and function values in $\{0,\dots,2^\beta\}$.
\item The vertex and edge names of $G$ form subsets of $\{1,\dots,t^{O(1)}\}$; given $x,t,\kappa,\pi$, one can decide membership in these sets, compute all incidences and port orders, and evaluate any vertex function at any argument, in space $O(\log t)$ and polynomial time.
\item $Z(G)$ is the number of choice strings $w\in\{0,1\}^{\bar t}$ whose computation follows $\pi$ and, at step $\bar t$, has halted and accepted (if $\kappa=\acc$) or is still running (if $\kappa=\run$). In particular $\sum_\pi Z(G^\kappa_{x,t,\pi})\le 2^{\bar t}$.
\item There are also networks $\tilde G=\tilde G^\kappa_{x,t,\pi}$ satisfying (a) and (b) such that $Z(\tilde G)$ is the number of computations that follow $\pi$ and satisfy $\kappa$ at step $\bar t$.
\end{enumerate}
\end{lemma}

\begin{proof}[Proof of \cref{lem:block}]
In $\beta$ steps a head moves by at most $\beta$ cells. On each tape it therefore stays within the window of at most three consecutive blocks centered on the block it occupies at the start of the interval, and the schedule $\pi$ determines this window for every interval.

The entering data of an interval consist of the machine state, the offsets of all $d+1$ heads within their starting blocks, and the contents of the window of each work head at the start of the interval. The leaving data consist of the state, the head offsets within the ending blocks prescribed by $\pi$, and the contents of the same work-tape windows at the end of the interval. Both take $O(\beta)$ bits.

For entering data $e$ and leaving data $e'$ of interval $j$, let $f_j(e,e')$ be the number of local choice strings $z\in\{0,1\}^\beta$ for which running $\mathcal M$ for $\beta$ steps from $e$ with choices $z$ produces $e'$ and moves every head into the block prescribed by $\pi$; in the last interval $j=J$ we also require the configuration at step $\bar t$ to satisfy $\kappa$. Then $0\le f_j(e,e')\le2^\beta$. Given $e$ and $e'$, one computes $f_j(e,e')$ in space $O(\log t)$ and polynomial time by replaying $\beta$ steps on $O(\beta)$ work cells for each $z\in\{0,1\}^\beta$, reading the input tape at the positions determined by $\pi$.

Take a Boolean variable for each bit of the leaving data of each interval $j=1,\dots,J$. The entering control data (state and head offsets) of interval $j$ are the leaving control data of interval $j-1$, or the initial state and zero offsets when $j=1$. The entering contents of each block in interval $j$'s window are the leaving contents of that block from the last earlier interval whose window contained it, or the initial blank contents if there is none. Thus every variable occurs in the constraint $f_j$ of the interval that writes it and in at most one later constraint: $f_{j+1}$ for control data, or $f_{j'}$ for the next interval whose window contains that tape block. A block visited by many intervals thus gives a chain of edges from one interval to the next. Substituting the known initial constants into $f_1,\dots,f_J$ gives a constraint system with $O(J\beta)=O(t)$ variables, each in one or two constraints, and $J$ constraints of arity $O(\beta)$, which we convert to a network $G$ as in \cref{sec:prelims}. This proves~(a). Part~(b) holds because the interval that last wrote any entering block can be found by scanning $\pi$ backward with counters of $O(\log t)$ bits.

For~(c), write each $f_j$ as a sum of indicators over $z_j\in\{0,1\}^\beta$. Each term of the expanded sum for $Z(G)$ specifies a full choice string $w=z_1\cdots z_J\in\{0,1\}^{\bar t}$ together with an assignment to all leaving-data variables. By induction on $j=1,\dots,J$, the product of the $J$ indicators for such a term is $1$ if the computation of $w$ follows $\pi$, satisfies $\kappa$ and has the assigned leaving data after each interval, and $0$ otherwise. Summing over the assignments and the choice strings gives~(c), and the last claim holds because every choice string follows exactly one schedule.

For~(d), modify $f_j$ so that it counts only local choice strings $z\in\{0,1\}^\beta$ whose bit is $0$ at every step after the machine has halted. Each computation corresponds to exactly one such string, its choices padded with zeros, which gives the networks $\tilde G^\kappa_{x,t,\pi}$.
\end{proof}

\subsection{From counting to simulation}

With \cref{lem:block} in hand, simulating $\mathcal M$ reduces to computing bits of network values through local access. A machine computes a nonnegative integer $Z$ in space $S$ if, given the binary index of a bit position, it outputs that bit of $Z$ in space $S$. We prove the following bound in \cref{sec:formulas,sec:labels,sec:pieces,sec:halving}.

\begin{theorem}\label{thm:counting}
Let a family of networks have logspace access at size $s$. Given $s$ and the description of a network $G$ in the family, $Z(G)$ can be computed in space $O(s/\sqrt{\log s})$ and time $2^{O(s/\sqrt{\log s})}$. The constants depend only on the family.
\end{theorem}

Enumerating the schedules costs $O(t/\log t)$ space, whatever the counting algorithm. We state the reduction for a general counting bound $D(s)$ so that this overhead stays visible.

\begin{theorem}\label{thm:transfer}
Let $D(s)\ge\log s$ be nondecreasing with $D(2s)=O(D(s))$. Suppose that the conclusion of \cref{thm:counting} holds with space $O(D(s))$ and time $2^{O(D(s))}$ for every family with logspace access at size $s$. Then for every $t(n)\ge n$, every language in $\NTIME[t]$ is decided by a deterministic machine in space $O(D(t)+t/\log t)$ and time $2^{O(D(t)+t/\log t)}$.
\end{theorem}

\begin{proof}
Let $\mathcal M$ decide a language in $\NTIME[t]$ with running time at most $c_{\mathcal M}t(n)$. For a candidate time bound $T\ge\max(|x|,4)$ and a condition $\kappa\in\{\acc,\run\}$, the networks $G^\kappa_{x,T,\pi}$ form a family with logspace access at size $s=c'_{\mathcal M}T$, for a constant $c'_{\mathcal M}$ depending only on $\mathcal M$ (\cref{lem:block}(a,b)). By \cref{lem:block}(c), and because all these values are nonnegative, some computation has halted and accepted (when $\kappa=\acc$) or is still running (when $\kappa=\run$) at step $\bar T$ if and only if $Z(G^\kappa_{x,T,\pi})\ne0$ for some schedule $\pi$.

To test this, the simulator runs through all strings $\pi$ of $2(d+1)J=O(T/\log T)$ bits, two for each entry of a schedule, skipping invalid encodings. For each valid schedule it reads bits $0,\dots,2T-1$ of $Z(G^\kappa_{x,T,\pi})$, which suffice since $Z(G^\kappa_{x,T,\pi})\le2^{\bar T}<2^{2T}$. The string and bit position take $O(T/\log T)$ bits, and each bit of a network value takes space $O(D(c'_{\mathcal M}T))=O(D(T))$, reused from bit to bit, so the test runs in space $O(D(T)+T/\log T)$ and time $2^{O(D(T)+T/\log T)}$.

Since $t(n)$ need not be constructible, the simulator uses the usual doubling. It tries the time bounds $T=T_0,2T_0,4T_0,\dots$ in turn, starting from $T_0=\max(|x|,4)$ and reusing space, and at each bound it first tests whether some computation is still running at step $\bar T$. As soon as none is, every computation has halted within $\bar T$ steps, and the simulator accepts if and only if some computation has accepted at step $\bar T$. Because $\mathcal M$ halts within $c_{\mathcal M}t(|x|)$ steps on all branches, the loop stops at a bound $T<2\max(c_{\mathcal M}t(|x|),T_0)$, and $D(2s)=O(D(s))$ gives the stated space and time bounds.
\end{proof}

\begin{proof}[Proof of \cref{thm:main}]
\Cref{thm:counting} supplies the hypothesis of \cref{thm:transfer} with $D(s)=s/\sqrt{\log s}$.
\end{proof}

The separations use the space hierarchy theorem in an almost-everywhere form, whose standard proof we recall in \cref{app:hierarchy}. Only \cref{cor:sep}(iii) needs this form.

\begin{lemma}[{\cite{SHL65}}]\label{lem:hierarchy}
Let $S(n)\ge n$ be space-constructible. There is a language $\mathcal L_S\in\DSPACE[S]$ such that for every deterministic machine deciding $\mathcal L_S$ there is $c>0$ such that, for all sufficiently large $n$, the machine visits more than $c\,S(n)$ work cells on some input of length $n$.
\end{lemma}

\begin{proof}[Proof of \cref{cor:sep}]
(i) Let $\mathcal L_t$ be the language of \cref{lem:hierarchy} for $S=t$. By \cref{thm:main}, every language in $\NTIME[t]$ is decided in space $O(t/\sqrt{\log t})$, which is less than $c\,t(n)$ for every $c>0$ and all large $n$. Thus $\mathcal L_t\notin\NTIME[t]$, while $\NTIME[t]\subseteq\DSPACE[t]$. Since $\NTIME[t]\subseteq\NSPACE[t]$ and $\mathcal L_t\in\DSPACE[t]\subseteq\NSPACE[t]$, we also have $\NTIME[t]\subsetneq\NSPACE[t]$. (ii) If $T=t\sqrt{\log t}$, then $\log T\ge\log t$, so $T/\sqrt{\log T}\le t$. (iii) The argument of~(i), applied to a single nondeterministic machine, is in \cref{app:proofs}. (iv) The same arguments apply with \cref{thm:counting-classes} in place of \cref{thm:main}, since it holds for every $t(n)\ge n$ as well.
\end{proof}

\section{Bitwise evaluation of integer formulas}\label{sec:formulas}

To compute a given bit of a sum, the evaluator sweeps from bit $0$ up to the target position, reading one bit from each summand at each column and maintaining a carry. This works even for sums with exponentially many terms, as in Valiant's exponential sums~\cite{Val79}. For a product of many factors it first forms a balanced tree of binary products. At a sum with $2^w$ children the evaluator keeps one $w$-bit index. At a product it can have $w$ binary multiplications open, each with its own bit position and carry. The evaluator also needs a way to recover the next operation from its address in the formula.

\begin{definition}\label{def:formula}
A \emph{formula} is a finite rooted tree in which every inner node is a sum node or a product node with an index length $w\ge0$; such a node has fan-in $2^w$, one child for each index in $\{0,1\}^w$, and its value is the sum or product, respectively, of the values of its children. Each leaf is labeled by an integer, its value. A node is named by its \emph{address}, the sequence of indices on the path from the root to it, each written in binary and preceded by its length in a self-delimiting code (such as the Elias gamma code~\cite{Eli75} of the length plus $1$), so that indices of length $0$ are visible.

For $\ell\ge1$, charge each sum node of index length $w$ the amount $w+\ell$ and each product node of index length $w$ the amount $\ell(w+1)$; the \emph{$\ell$-cost} of a formula is the largest total charge of the inner nodes on a path from the root to a leaf.

A formula given by an input is \emph{$S$-explicit} if some always-halting deterministic machine (an \emph{address machine}), reading the input and an address, computes in space $S$ the kind and index length of the node there and, at a leaf, its value in binary; this is a uniformity condition in the spirit of Ruzzo's direct connection language~\cite{Ruz81}.
\end{definition}

The charges match what the evaluator of \cref{lem:formula} keeps, with $\ell$ standing for the length of a bit position. A sum node keeps its index, current column and carry, and a product node, unfolded into $w$ levels of binary products, keeps a bit position and a carry at each level. The address machine starts every query afresh, so the evaluator can reuse its $S$ cells. Brute force is already a formula of this kind. For a network $G$ with $M$ edges, take a sum node of index length $M$, with one child for each edge assignment $x\in\{0,1\}^M$. Each child is a product node of index length $\lceil\log|V(G)|\rceil$, with the leaf $f_v(x|_{\delta(v)})$ at the index for vertex $v$ and the leaf $1$ at indices that name no vertex. This formula has value $Z(G)$. Its $\ell$-cost is $M+O(\ell\log s)$, and with logspace access it is $O(\log s)$-explicit.

The evaluation computes bits, and values may be negative. Bit $j$ of an integer $V$ means bit $j$ of the least nonnegative residue of $V$ modulo $2^{j+1}$, so that a negative integer has its bits in two's complement.

\begin{proposition}\label{lem:formula}
Let $\ell\ge1$, and let a formula of $\ell$-cost $D$, with index lengths below $2^\ell$, be $S$-explicit for an input of length $n$, where $S\ge\log(n+2)$ and every leaf value has absolute value below $2^S$. Given $j<2^\ell$, bit $j$ of its value can be computed in space $O(D+S+\ell)$ and time $2^{O(D+S+\ell)}$.
\end{proposition}

\begin{proof}
First replace every product node of index length $w$ by a balanced binary tree of depth $w$, whose left and right choices are the bits of the old index. For a binary string $z$ of length at most $w$, let $P_z$ be the product of the children whose index begins with $z$, so that $P_z=P_{z0}P_{z1}$ for $|z|<w$, and $P_z$ is the child $z$ for $|z|=w$. A product node of index length $w$ thus becomes $w$ levels of binary products, which fit within its charge $\ell(w+1)$, and the strings $z$ become part of the address (when querying the address machine at a leaf, the $w$ bits of $z$ are passed as a single $w$-bit index matching \cref{def:formula}, rather than $w$ separate $1$-bit indices).

For a subformula $\varphi$, write $b_i(\varphi)$ for bit $i$ of its value. The evaluator computes $b_j(\varphi)$ depth first by the schoolbook rules, as Borodin evaluates shallow circuits in small space~\cite{Bor77}. At an inner node it scans the columns $i=0,1,\dots,j$, starting from the carry $\gamma_0=0$, and puts
\[
b_i(\varphi)=(\gamma_i+A_i)\bmod2,\qquad\gamma_{i+1}=\Bigl\lfloor\frac{\gamma_i+A_i}2\Bigr\rfloor,
\]
where the column total is
\[
A_i=\sum_\theta b_i(\text{child }\theta)\quad\text{at a sum node},\qquad A_i=\sum_{\alpha=0}^{i}b_\alpha(P_{z0})\,b_{i-\alpha}(P_{z1})\quad\text{at a binary product}.
\]
Each bit of a child comes from a recursive call, whose space is released afterward. At a leaf the evaluator queries the address machine for the value; for a negative leaf $-m$ ($m\ge1$), bit $i$ is the complement of bit $i$ of $m-1$. These are the rules for adding and multiplying modulo $2^{j+1}$, so by induction the evaluator computes $b_j(\varphi)$ correctly for values of either sign.

At a sum node with $2^w$ children the carry stays at most $2^w$, and at a binary product it stays at most $j+1$. Since $j<2^\ell$, a sum node's frame holds $i$, the carry and the running total in $O(w+\ell)$ bits beyond its index, and a binary product node's frame takes $O(\ell)$ bits. At any moment the stack holds one frame for each node on the path from the root to the current node, and the address holds the indices on the path, each with its length in $O(\ell)$ bits. Together they take $O(D)$ bits, the requested bit position takes $O(\ell)$ bits, and the address machine reuses its $S$ cells from call to call, for total space $B=O(D+S+\ell)$. The recursion has bounded depth, so the evaluator halts and never repeats a configuration. Since the input and the binary encoding of $j$ have length $n+O(\ell)$, it has at most $(n+\ell+2)\,2^{O(B)}$ configurations, and $S\ge\log(n+2)$ gives the time bound $2^{O(D+S+\ell)}$.
\end{proof}

Evaluating the formula modulo small primes $p\le s^{O(1)}$ would avoid carries and product unfolding, and would already suffice for $\NTIME$, $\CeqTIME$, $\ParTIME$ and $\ModTIME$ (testing zero across primes up to a polynomial bound, or evaluating modulo $2$ or $r$). Bitwise evaluation gives every binary digit of $Z(G)$ directly, handling $\PPTIME$ and exact $\#3$-SAT counts without logspace Chinese-remainder conversion~\cite{CDL01}.

\section{Labels and cliques}\label{sec:labels}

To shorten the evaluator's indices, we group the vertices of the network into the nodes of a clique and then merge nodes repeatedly. Every pair of nodes shares a label, and a weight budget for the pair bounds the length of its code. Here we define the labels, bound their codes and build the first clique, with potential $O(s^2)$.

\subsection{Labels and their codes}\label{sec:labelcodes}

A label records what two nodes send each other, as a multiset of requests in each direction. Initially it encodes a string of bits; after a merge it holds what two rows or columns share.

A request has a type $i\in\N=\{0,1,2,\dots\}$ and weight $i+1$. A multiset $\sigma$ of requests has a multiplicity $\mu_\sigma(i)\in\N$ for every type, almost all zero, and its weight is
\[
\wt\sigma=\sum_i\mu_\sigma(i)\,(i+1).
\]
A label is a pair $\lambda=(\sigma_1,\sigma_2)$ of multisets of requests, with weight $\wt\lambda=\wt\sigma_1+\wt\sigma_2$. Let $\Lambda(a)$ be the set of labels of weight exactly $a$, and $\Lambda_{\le}(a)$ the set of labels of weight at most $a$. A multiset of requests is an integer partition of its weight, with a request of type $i$ as a part of size $i+1$, so a label is a pair of partitions. There are $\exp(\Theta(\sqrt W))$ partitions of $W$~\cite{HR18}, and \cref{lem:codes} gives labels of weight $W$ codes of $O(\sqrt W)$ bits that can be read in small space.

We encode a bit string $\theta$ of length $b$ by a label $\mathrm{enc}(\theta)=(\sigma_1,\sigma_2)$. For each position $\nu=1,\ldots,b$, put one request of type $\nu-1$ in $\sigma_1$ if $\theta_\nu=1$ and in $\sigma_2$ if $\theta_\nu=0$. Thus $101$ has first multiset $\{0,2\}$ and second multiset $\{1\}$, of weight $1+2+3=6$. In general the weight is $b(b+1)/2$, and the multiset containing each type records the corresponding bit.

In a clique (\cref{sec:cliques}) every pair of nodes $u<v$, compared by their names in lexicographic order, has a label $(\sigma_1,\sigma_2)$. Here $\sigma_1$ holds the requests that $u$ sends to $v$, and $\sigma_2$ those that $v$ sends to $u$. Each endpoint sees the label as a pair $(\out,\inn)$ of the requests it sends and receives: $u$ sees $(\sigma_1,\sigma_2)$, and $v$ sees $(\sigma_2,\sigma_1)$.

\begin{lemma}\label{lem:codes}
Put $\mathrm{len}(0)=0$ and $\mathrm{len}(a)=\lfloor28\sqrt a\rfloor+2$ for $a\ge1$, so that $\mathrm{len}(a)\le30\sqrt a$ for all $a\ge0$. For every $a\ge0$ there is an injective map from $\Lambda_{\le}(a)$ into $\{0,1\}^{\mathrm{len}(a)}$. Given $a$ and read access to a string, one can decide whether it is the code of a label and, for a valid code, compute the weight, query the multiplicity of any type in either multiset, and stream the sorted list of nonzero type-multiplicity pairs, all in space $O(\log(a+2))$.
\end{lemma}

\begin{proof}
The only label of weight $0$ is the empty one, and its code is the empty string. Let $\sigma$ be a multiset of requests of weight $W$, let $p_1<\dots<p_m$ be the distinct weights of its requests, and let $\mu_\nu\ge1$ be the number of requests of weight $p_\nu$. Encode $\sigma$ by the Elias gamma codes~\cite{Eli75} of $m+1$ and, for $\nu=1,\dots,m$, of the gap $g_\nu=p_\nu-p_{\nu-1}$ (with $p_0=0$) and of $\mu_\nu$. The gamma code of $x\ge1$ has $2\lfloor\log x\rfloor+1$ bits, and a concatenation of gamma codes can be parsed from the left. The $p_\nu$ are distinct positive integers with sum at most $W$, so $m\le\sqrt{2W}$, and the code of $m+1$ has at most $2m+1$ bits.

For $j\ge1$ let $r_j$ be the number of gaps of length at least $2^j$ and $r'_j$ the number of multiplicities at least $2^j$. The gap $g_\nu$ is a summand of each of the $m-\nu+1$ numbers $p_\nu,\dots,p_m$, so $W\ge\sum_\nu p_\nu\ge2^j(1+2+\dots+r_j)\ge2^{j-1}r_j^2$. The weights with multiplicity at least $2^j$ are distinct, so $W\ge2^j(1+2+\dots+r'_j)\ge2^{j-1}r_j'^2$. Hence $r_j,r'_j\le\sqrt{2W}\,2^{-j/2}$, and the gaps and multiplicities take
\[
\sum_\nu\bigl(2\lfloor\log g_\nu\rfloor+2\lfloor\log\mu_\nu\rfloor+2\bigr)=2m+2\sum_{j\ge1}(r_j+r'_j)\le2m+\frac4{\sqrt2-1}\sqrt{2W}
\]
bits. In all, $\sigma$ takes at most $(4+\frac4{\sqrt2-1})\sqrt{2W}+1\le19.4\sqrt W+1$ bits.

For $a\ge1$, encode a label $(\sigma_1,\sigma_2)\in\Lambda_{\le}(a)$ by the codes of $\sigma_1$ and $\sigma_2$, followed by zeros up to length $\mathrm{len}(a)$. Writing $a_i=\wt\sigma_i$, we have $\sqrt{a_1}+\sqrt{a_2}\le\sqrt{2a}$ since $a_1+a_2\le a$, so the two codes take at most $19.4\sqrt{2a}+2\le28\sqrt a+2$ bits. A string of length $\mathrm{len}(a)$ is a valid code if and only if it parses into two such codes of total weight at most $a$, followed by zeros. The multiplicity of type $i$ is the multiplicity listed for weight $i+1$, or $0$. All of this is computed by scanning the string with counters of $O(\log(a+2))$ bits, rejecting as soon as a running total exceeds $a$.
\end{proof}

\subsection{Cliques and their potential}\label{sec:cliques}

The recursion acts on cliques, networks in which every pair of nodes shares a label of a prescribed weight.

\begin{definition}\label{def:clique}
Let $h\ge0$ and $q=2^h$. A \emph{clique} $\mathcal C$ with \emph{name length} $h$ has nodes $\{0,1\}^h$, a \emph{budget} $a_{uv}=a_{vu}\in\N$ for every unordered pair of distinct nodes, and for every node $v$ a table $T_v\colon\prod_{u\ne v}\Lambda(a_{uv})\to\Z$. Its value is
\[
Z(\mathcal C)=\sum_\theta\ \prod_vT_v(\theta_v),
\]
summed over one label $\theta_{uv}=\theta_{vu}\in\Lambda(a_{uv})$ for every pair, where $\theta_v=(\theta_{uv})_{u\ne v}$. Its \emph{potential} is
\[
\Phi(\mathcal C)=(q-1)^2\sum_{\{u,v\}}a_{uv},
\]
the sum running over unordered pairs.
\end{definition}

The potential limits the cost of writing the labels down. By \cref{lem:codes} and Cauchy--Schwarz over the $\binom q2$ pairs, the labels of all pairs fit in
\[
\sum_{\{u,v\}}\mathrm{len}(a_{uv})\le30\sqrt{\tbinom q2\sum a_{uv}}\le30\sqrt{\Phi(\mathcal C)}
\]
bits, so brute force over the labels of a clique uses an index of $O(\sqrt\Phi)$ bits. Our potential squares the potential $q\norm b_2$ of~\cite{Zhu26}, the number of nodes times the Euclidean norm of the vector $b$ of widths, with a weight budget in place of each squared width. The factor $(q-1)^2$ absorbs the scaling of weights by packing (\cref{lem:energy}).

\subsection{The first clique}\label{sec:top}

The recursion starts from a clique built from the network, with potential $O(s^2)$. Consider a family of networks with logspace access at size $s$, and a network $G$ in it with $M=O(s)$ edges and maximum degree $\Delta=O(\log s)$. We may assume that $s$ is sufficiently large. Let $h_*$ be the largest power of $2$ with $2^{3h_*}\le s$, and put $q_*=2^{h_*}$. Then $q_*^3\le s<q_*^6$, so $h_*=\Theta(\log s)$, and halving the name length repeatedly from $h_*$ ends at $1$.

We use the encoding $\mathrm{enc}$ of \cref{sec:labelcodes} for the strings of edge bits in the first clique. A label encodes a $b$-bit string exactly when it has one occurrence of each type below $b$ in its two multisets together and no other requests. In this case $\theta_\nu=\mu_{\sigma_1}(\nu-1)$, so $\mathrm{enc}$ is injective.

As in Williams's algorithm for $2$-CSP~\cite{Wil05}, the first clique groups the vertices of $G$ into half of its $q_*$ nodes. Because a pair sharing $b$ bits has budget $b(b+1)/2$, concentrating $\Theta(M/q_*)$ edges on each of $\Theta(q_*)$ pairs (instead of $O(M/q_*^2)$ per pair) would inflate the potential to $\Theta(q_*s^2)$. To spread edges evenly in deterministic logspace (rather than with a random partition), we subdivide every edge by an equality test, place the tests in the other half of the nodes so that every edge joins two nodes and no table sums over edges, and distribute the tests for each pair of vertex groups cyclically across the test nodes. Rounding the cyclic distribution adds at most $O(q_*)$ extra bits to each of the $q_*^2$ pairs; since $q_*^3\le s$, these extra bits total $O(s)$ and the potential stays $O(s^2)$.

\begin{lemma}\label{lem:top}
There is a clique $\mathcal C_0$ with name length $h_*$ and value $Z(G)$ such that:
\begin{enumerate}[label=(\alph*)]
\item $\Phi(\mathcal C_0)=O\bigl((M+q_*\Delta+q_*^3)^2\bigr)=O(s^2)$;
\item every table entry of $\mathcal C_0$ is a single product of values of functions of $G$, tests of whether labels are encodings of strings, and tests of whether two bits agree;
\item every budget of $\mathcal C_0$, and every factor of a table entry, given read access to the codes of its labels, can be computed in space $O(\log s)$ with logspace access to $G$, and every table entry has at most $s^{O(1)}$ factors.
\end{enumerate}
\end{lemma}

The proof is in \cref{app:proofs}.

\section{Crossing pieces}\label{sec:pieces}

A merge must pass every crossing through one of two cuts, and across either cut the crossing needs all of its bits. We split the crossing into pieces that trade off the two cuts. For diagonals of total weight $H$, the pieces $\Pi_k$, one for each even grade $k$ with $|k|\le2H$, add up to the crossing. The piece of grade $k$ factors through messages of weight at most $H+k/2$ across the row cut and $H-k/2$ across the column cut (\cref{cor:cuts}). The two budgets always add up to $2H$, which \cref{sec:halving} turns into the halving of the potential. The grid recursion of \cref{sec:halving} uses only \cref{lem:atone,cor:cuts,lem:transport} from this section.

Fix a rectangle with corners $x,y$ in its upper row and $u,v$ in its lower row, so that $x,v$ are the ends of one diagonal and $y,u$ of the other. Each corner sees the label of its diagonal as a pair $(\out,\inn)$, and we identify a corner with this view, whose weight $\wt\out+\wt\inn$ is that of the label. We let the labels at $x$ and $v$ have weight $a$ and those at $y$ and $u$ weight $b$, and put $H=a+b$. The crossing is $[x=v][y=u]$, where $[x=v]$ means that $\out_x=\inn_v$ and $\inn_x=\out_v$ (so the two corners agree on the underlying label, with what one sends matching what the other receives).

The row cut separates $(x,y)$ from $(u,v)$, and the column cut separates $(x,u)$ from $(y,v)$. A function of the four views factors across a cut through messages from a set $\mathcal S$ if it is a sum, over $m\in\mathcal S$, of a function of $m$ and the views on one side times a function of $m$ and the views on the other. The two sides agree on a message, each computes an integer from the message and what it sees, and the function is the sum of the products. When $\mathcal S=\{0,1\}^c$ this is Anthropic's notion of factoring through $c$ bits~\cite{Ant26}, and in the language of communication complexity~\cite{KN97} the function has rank at most $|\mathcal S|$ across the cut. The recursion asks for more than a rank bound. A message becomes part of a new label that will be cut again, so messages must be labels of bounded weight, with factors computable in small space (\cref{lem:transport}).

The one-bit identity~\eqref{eq:onebit} is the smallest example. As $4\times4$ matrices, its two terms have ranks $4$ and $1$ across the row cut and $1$ and $4$ across the column cut, where the crossing has rank $4$ across both. Grouping the terms of its coordinatewise product over strings of equal length gives polynomially many pieces in the string length~\cite[Appendix~H]{Ant26}, and Anthropic's operators narrow the sum of the two cut bit widths to $2\sqrt2\,b+O(\log b)$~\cite[Appendix~B]{Ant26}. Ours come from walks on the cube, with detours that cancel the joins a shared message creates along the sides and step lengths that define the grade.

\subsection{Walks on the cube}

For $i,j\in\N$, let $i\oplus j$ be the bitwise exclusive or of their binary expansions, read as an integer, which is the dyadic sum of Walsh analysis~\cite{SWS90}, and let $\ip ij$ be the parity of the number of positions where both have a one. A \emph{step} from type $i$ to type $j$ has length
\[
d(i,j)=i\oplus j
\]
and sign $(-1)^{\ip ij}$. Thus $d$ is the Hamming distance in which bit $e$ has length $2^e$, and the signs are the entries of a Walsh--Hadamard matrix. Some steps will be allowed a \emph{detour}, which adds $2$ to the length of the step and reverses its sign. Without detours, the two-step walks from a type back to itself have exactly one walk of each even length; with detours, the walks of positive length cancel in pairs (\cref{lem:test}).

The least significant bit of $i\oplus j$ is the parity of $i+j$, so $d(i,j)\equiv i+j\pmod 2$. Beyond this parity, the accounting below uses only the two inequalities
\begin{equation}\label{eq:metric}
d(i,j)\le i+j\qquad\text{and}\qquad j\le i+d(i,j).
\end{equation}

A \emph{walk} from $i$ to $j$ through $\tau$ is a step from $i$ to an intermediate type $\tau\in\N$ followed by a step from $\tau$ to $j$, where the first step may take a detour. Its length is $d(i,\tau)+d(\tau,j)$, plus $2$ with a detour, and its sign is $(-1)^{\ip i\tau+\ip\tau j}$, reversed by a detour.

\begin{lemma}\label{lem:test}
Let $i,j\in\N$ and $r\in\Z$. There are finitely many walks from $i$ to $j$ of length $r$, and their signs add up to $[i=j][r=0]$. More precisely, there is a sign-reversing involution on these walks with at most one fixed point: the walk through $\tau=i$ without a detour, when $i=j$ and $r=0$.
\end{lemma}

\begin{proof}
Every walk of length $r$ has $\tau\le i+d(i,\tau)\le i+r$ by~\eqref{eq:metric}, so there are finitely many. Suppose $i\ne j$, and fix the lowest position $e$ where $i$ and $j$ differ. Pair each walk with the walk that has bit $e$ of $\tau$ flipped and the same detour. In position $e$ exactly one of $i\oplus\tau$ and $\tau\oplus j$ has a one, before the flip and after it, so the flip moves the length $2^e$ from one step to the other and keeps the total. It reverses the sign, because $\ip i\tau+\ip\tau j$ has the parity of $\ip{i\oplus j}\tau$, and $i\oplus j$ has a one in position $e$.

Suppose $i=j$. Then a walk has sign $1$ and length $2(i\oplus\tau)$, or sign $-1$ and length $2(i\oplus\tau)+2$ with a detour, so walks of odd or negative length do not exist. At length $0$ the only walk goes through $\tau=i$ without a detour. At length $2c$ with $c\ge1$ there are exactly two, through $\tau=i\oplus c$ without a detour and through $\tau=i\oplus(c-1)$ with one, and we pair them.
\end{proof}

\subsection{Routing pieces}

For each rectangle, a single message crosses the cut. It lists the requests and forgets which corner sent each one and which corner will receive it. Consider one request that crosses the row cut. It meets the message at an intermediate type $\tau$, and at each of its two corners it either copies, which requires its type there to be $\tau$, or steps between its type and $\tau$. Since the message hides where a request came from, every upper corner is joined to every lower corner, and the choices at the two ends of a request combine into a rule for its pair of corners.

If all four corners copied, the sides would get equality tests just like the diagonals. Instead, we let $y$ and $u$ copy and let $x$ and $v$ step, with a detour allowed at $x$. Across the row cut, a request along the diagonal $xv$ becomes a walk, which cancels unless it joins equal types with length $0$ (\cref{lem:test}). Along $yu$ its two copies force equal types. Along a vertical side it becomes a step, with a detour allowed on $xu$. The diagonals thus get their equality tests. The column cut, with rows and columns exchanged (swapping $y$ and $u$ while fixing $x$ and $v$), puts steps on the horizontal sides, with a detour allowed on $xy$. Since a step has the same length and sign in both directions, the rules ignore direction: diagonals join equal types, sides take steps, and only the sides at $x$ allow detours (\cref{fig:routing}(a)).

Now let all the requests at the four corners travel at once. An occurrence of a request at a corner is a \emph{source} if the corner sends it (in $\out$) and a \emph{target} if it receives it (in $\inn$). At each corner, we list sources by type, numbering the occurrences of each type. Sources of the same type are distinct; targets of the same type are interchangeable and specified only by their multiplicities (so matching equal multisets along a diagonal has multiplicity~$1$ rather than a factorial).

A \emph{routing} $\rho$ sends every source at every corner to a target at another corner, meeting every target multiplicity: each corner receives as many sources of each type as its incoming multiset holds. Equivalently, a routing is a perfect matching of the sources to the targets in which targets of the same type at the same corner are interchangeable. A source together with its target is a \emph{transfer} of $\rho$, sent from one corner to another, and it travels along the pair of corners at its two ends. Along a diagonal it must join equal types. Along a side it is a step between its two types, and along the sides $xu$ and $xy$ at $x$ the routing also decides whether it takes a detour. The sign of $\rho$ is the product of the signs of its steps and detours. Its grade is the total length of its steps along the vertical sides $xu,yv$ minus their total length along the horizontal sides $xy,uv$, detours included. For every integer $k$, the piece of grade $k$ is the signed count
\[
\Pi_k(x,y,u,v)=\sum_{\rho\,:\,\mathrm{grade}(\rho)=k}\mathrm{sign}(\rho).
\]
There are finitely many routings, so only finitely many pieces are nonzero.

Every grade is even and has absolute value at most $2H$. A transfer between types $i$ and $j$ adds to the grade a number congruent to $(i+1)+(j+1)$ modulo $2$ and at most $(i+1)+(j+1)$ in absolute value: on a side it adds $\pm d(i,j)$, or $\pm(d(i,j)+2)$ with a detour, where $d(i,j)\equiv i+j\pmod 2$ and $d(i,j)+2\le(i+1)+(j+1)$ by~\eqref{eq:metric}; on a diagonal it adds $0$, and $i=j$. Every occurrence at a corner is an end of exactly one transfer of $\rho$, and the occurrences at the four corners weigh $2a+2b=2H$ in all, so $\Pi_k=0$ unless $k$ is even and $|k|\le2H$.

\begin{lemma}\label{lem:atone}
If $\wt x=\wt v$, then $\sum_k\Pi_k(x,y,u,v)=[x=v][y=u]$.
\end{lemma}

\begin{proof}
Pair each routing that has a transfer along a side at $x$ with the routing that differs only in whether the first such transfer, in a fixed order, takes a detour. The two have opposite signs and cancel in the sum over all grades. The surviving routings are those in which every transfer at $x$ travels along the diagonal $xv$.

In such a routing every source at $x$ goes to a target of the same type at $v$, and every target at $x$ receives a source of the same type from $v$. These transfers use occurrences at $v$ of total weight $\wt x=\wt v$, and every request has positive weight, so they exhaust all occurrences at $v$. Hence $\out_x=\inn_v$ and $\inn_x=\out_v$, and no transfer travels along $vy$ or $vu$. The remaining transfers at $y$ and $u$ must then travel along $yu$, forcing $\out_y=\inn_u$ and $\inn_y=\out_u$ (in particular, if $\wt y\ne\wt u$, no such routing exists and both sides vanish). Conversely, if $x=v$ and $y=u$, there is exactly one such routing, sending every source to its own type at the opposite corner, and its sign is $1$.
\end{proof}

This pairing shifts the grade by $\pm2$, so a single piece may be nonzero on corners that disagree, just as the terms of the one-bit identity are.

\begin{lemma}\label{lem:symmetry}
For every $k\in\Z$, $\Pi_k(x,y,u,v)=\Pi_{-k}(x,u,y,v)$.
\end{lemma}

\begin{proof}
The right side transposes the rectangle, reflecting it in its diagonal $xv$, so that $u$ becomes the upper corner and $y$ the lower one. A routing for $(x,y,u,v)$ is also a routing for $(x,u,y,v)$, since every source and target stays the same and $x$ keeps its detours. Its transfers keep their ends, but vertical sides become horizontal and horizontal sides vertical. Every routing therefore keeps its sign, while its grade changes sign.
\end{proof}

For one-bit labels, the pieces can be written out directly. Let $x,y,u,v$ now denote the encoded bits; because the upper corners $x,y$ precede the lower corners $u,v$ lexicographically on their respective diagonals ($x<v$ and $y<u$), a $1$ is a source at an upper corner and a target at a lower one (and a $0$ is the reverse). Every request has type $0$, so steps have length $0$ and sign $1$, and only detours move the grade. Since each transfer joins a source to a target, a pairing of the corners is allowed when its endpoint bits agree on a diagonal or a vertical side and differ on a horizontal side. The diagonal pairing gives one routing, of grade $0$; the vertical pairing gives one of grade $0$ and, with a detour, one of grade $2$ and sign $-1$; the horizontal pairing likewise gives grades $0$ and $-2$. Hence
\[
\Pi_0=2[x+y=u+v],\qquad\Pi_2=-[x=u][y=v],\qquad\Pi_{-2}=-[x\ne y][u\ne v],
\]
where $\Pi_0$ counts the two matchings whenever the corners hold two sources and two targets. Their row and column ranks over $\mathbb Q$ are $(3,3)$, $(4,1)$ and $(1,4)$, against $(4,4)$ for the crossing; they differ from the two terms of~\eqref{eq:onebit}.

\subsection{Factoring across the two cuts}

To factor a piece across the row cut, we cut every transfer that crosses it. A message $m=(m_\downarrow,m_\uparrow)$ is a label whose first multiset $m_\downarrow$ is sent downward across the row cut and whose second multiset $m_\uparrow$ is sent upward. A transfer that crosses the row cut meets the message at an intermediate type $\tau$: if its type at a corner is $i$, it steps between $i$ and $\tau$ at $x$ or $v$ (with a detour allowed at $x$) and copies at $y$ or $u$ (requiring $i=\tau$).

Cutting every crossing transfer leaves a smaller routing problem on each side. An \emph{upper half-routing} for views $x,y$ and a message $m$ sends every source at $x$ or $y$ either to a target at the other upper corner or downward to a target of $m_\downarrow$, and sends every source of $m_\uparrow$ to a target at $x$ or $y$. It must meet the incoming multiplicities of $x$ and $y$, and the downward transfers must have exactly the multiplicities of $m_\downarrow$. Thus the requests of $m_\downarrow$ act as interchangeable targets, while those of $m_\uparrow$ act as numbered sources, just as at a corner.

As in a routing, transfers between $x$ and $y$ are steps, and an upper half-routing decides which of its steps at $x$ take detours. Its sign is the product of the signs of its steps and detours. Its grade is the total length of its steps across the cut, counted positively, minus the total length of its transfers between $x$ and $y$, detours included in both. For every integer $c$, let $\Nup_c(x,y;m)$ be the signed count of upper half-routings of grade $c$. \emph{Lower half-routings} for $u,v$ and $m$ are defined symmetrically, with $m_\downarrow$ as numbered sources, $m_\uparrow$ as interchangeable targets, horizontal steps between $u$ and $v$, cross-cut steps only at $v$, and no detours; their signed count at grade $c$ is $\Ndown_c(u,v;m)$ (\cref{fig:routing}(b)).

\begin{figure}[htb]
\centering
\begin{tikzpicture}[
  cpt/.style={circle,fill,inner sep=0pt,minimum size=4pt},
  msg/.style={draw,rounded corners=2.5pt,fill=gray!12,font=\small,inner sep=3.5pt}]
\begin{scope}
  \node[cpt,label={[font=\small]above left:$x$}] (xa) at (0,2.4) {};
  \node[cpt,label={[font=\small]above right:$y$}] (ya) at (3.2,2.4) {};
  \node[cpt,label={[font=\small]below left:$u$}] (ua) at (0,0) {};
  \node[cpt,label={[font=\small]below right:$v$}] (va) at (3.2,0) {};
  \draw[thick] (xa)--(va);
  \draw[thick] (ya)--(ua);
  \draw[thick,densely dashed] (xa)--node[above,font=\scriptsize]{step / detour}(ya);
  \draw[thick,densely dashed] (xa)--node[left,font=\scriptsize,align=right]{step /\\detour}(ua);
  \draw[thick,densely dashed] (ya)--node[right,font=\scriptsize]{step}(va);
  \draw[thick,densely dashed] (ua)--node[below,font=\scriptsize]{step}(va);
  \node[font=\scriptsize,fill=white,inner sep=1.2pt] at (1.6,1.2) {equal type};
  \node[font=\small] at (1.6,-0.95) {(a)};
\end{scope}
\begin{scope}[xshift=5.6cm]
  \draw[gray,thick,dotted] (-0.7,1.2)--(5.0,1.2) node[right,black,font=\footnotesize]{row cut};
  \node[cpt,label={[font=\small]above left:$x$}] (xb) at (0,2.4) {};
  \node[cpt,label={[font=\small]above right:$y$}] (yb) at (4.0,2.4) {};
  \node[cpt,label={[font=\small]below left:$u$}] (ub) at (0,0) {};
  \node[cpt,label={[font=\small]below right:$v$}] (vb) at (4.0,0) {};
  \node[msg] (mb) at (2.0,1.2) {$m=(m_\downarrow,m_\uparrow)$};
  \draw[thick,densely dashed] (xb)--node[above,font=\scriptsize]{step / detour}(yb);
  \draw[thick,densely dashed] (ub)--node[below,font=\scriptsize]{step}(vb);
  \draw[thick,densely dashed] (xb)--node[below left,font=\scriptsize,inner sep=1pt,xshift=-3pt,yshift=3pt,align=right]{step /\\detour}(mb.north west);
  \draw[thick,densely dashed] (mb.south east)--node[above right,font=\scriptsize,inner sep=1.5pt]{step}(vb);
  \draw[thick] (yb)--node[below right,font=\scriptsize,inner sep=1.5pt]{copy}(mb.north east);
  \draw[thick] (mb.south west)--node[above left,font=\scriptsize,inner sep=1.5pt]{copy}(ub);
  \node[font=\footnotesize,anchor=west] at (4.35,1.8) {$\Nup_{k-c}(x,y;m)$};
  \node[font=\footnotesize,anchor=west] at (4.35,0.6) {$\Ndown_{c}(u,v;m)$};
  \node[font=\small] at (2.0,-0.95) {(b)};
\end{scope}
\end{tikzpicture}
\caption{(a) Transfer rules of a routing: diagonals join equal types (solid), sides take Boolean-cube steps (dashed), and only the sides at $x$ allow detours, which add $2$ to the length and reverse the sign. The grade counts vertical steps positively and horizontal steps negatively. (b) Factoring across the row cut (dotted, \cref{lem:rowcut}): the two half-routings glue through the message $m$, and composing them recovers~(a). Along $xv$, two steps through $\tau\in m$ form the walk of \cref{lem:test}, whose cancellations force equal types; along $yu$, two copies force them directly; along $xu$ and $yv$, a step and a copy make one step.}
\label{fig:routing}
\end{figure}

\begin{lemma}\label{lem:rowcut}
Let $x,v$ have weight $a$ and $y,u$ weight $b$. Every upper half-routing for $x,y$ and $m$, and every lower half-routing for $u,v$ and $m$, has grade at least $\wt m-H$. For every integer $k$,
\[
\Pi_k(x,y,u,v)=\sum_m\sum_c\Nup_{k-c}(x,y;m)\,\Ndown_c(u,v;m),
\]
and only finitely many terms of the sum are nonzero.
\end{lemma}

\begin{proof}
We first bound the grades. Fix an upper half-routing for $m$, and give every occurrence of type $i$ at $x$ or $y$ its weight $i+1$. These occurrences weigh $H$ in all, and each lies at an end of exactly one transfer. A transfer between $x$ and $y$, of types $i$ and $j$, adds at least $-d(i,j)-2\ge-(i+1)-(j+1)$ to the grade by the first inequality of~\eqref{eq:metric}. A message request of type $\tau$, met at a corner occurrence of type $i$, adds at least $\tau-i=(\tau+1)-(i+1)$: for a step this is the second inequality of~\eqref{eq:metric}, and a copy has $\tau=i$. Every request of the message is met exactly once, so the grade is at least $\wt m-H$. The same argument applies to lower half-routings. Hence every nonzero term satisfies $\wt m-H\le c\le k-\wt m+H$; only finitely many messages satisfy this, only finitely many $c$ for each, and for each message there are finitely many half-routings.

Now glue. Given an upper and a lower half-routing for $m$, join the downward transfers of type $\tau$ in the upper half-routing, taken in a fixed order on the sources at $x$ and $y$, one by one to the numbered sources of type $\tau$ of $m_\downarrow$ in the lower half-routing, and likewise join the upward transfers, taken in a fixed order on the sources at $u$ and $v$, to the numbered sources of $m_\uparrow$ in the upper half-routing. The result assigns every source at a corner to a target at another corner, meeting every target multiplicity; it also gives every cross-cut transfer an intermediate type and fixes the detours at $x$. Its grade counts the steps along $xu$ and $yv$ and the walks along $xv$ positively, the steps along $xy$ and $uv$ negatively, and copies as $0$, detours included. Cutting in the same order inverts the gluing, so every such assignment arises from exactly one pair of half-routings, whose signs multiply and whose grades add. The right side of the lemma is therefore the signed count of assignments of grade $k$.

An assignment need not be a routing: a transfer along the diagonal $xv$ is a walk from its type $i$ at $x$ through its intermediate type to its type $j$ at $v$, and $i$ may differ from $j$. Take the first transfer along $xv$, in a fixed order, whose walk is paired by \cref{lem:test}, and replace its walk by its partner. The partner is paired too and every other transfer stays fixed, so the same transfer is chosen again and the replacement is an involution. It changes the intermediate type and the detour of that transfer, and hence possibly the message, which is harmless because the sum runs over all messages. It preserves the length, and therefore the grade, and it reverses the sign, so these assignments cancel in pairs. In the remaining assignments, every transfer along $xv$ takes the unpaired walk between equal types, every transfer along $yu$ joins equal types because both ends copy, and every transfer along $xu$ or $yv$ is the step of its side, with the detour chosen at $x$. These are precisely the routings of grade $k$, with their signs.
\end{proof}

\begin{corollary}\label{cor:cuts}
If $x,v$ have weight $a$ and $y,u$ have weight $b$, then for every even $k$ with $|k|\le2H$,
\begin{align*}
\Pi_k&=\sum_{m\in\Lambda_{\le}(H+k/2)}\ \sum_c\Nup_{k-c}(x,y;m)\,\Ndown_c(u,v;m)\qquad\text{(row cut)},\\
\Pi_k&=\sum_{m\in\Lambda_{\le}(H-k/2)}\ \sum_c\Nup_{-k-c}(x,u;m)\,\Ndown_c(y,v;m)\qquad\text{(column cut)},
\end{align*}
where only $c$ with $\wt m-H\le c\le H\pm k-\wt m$ contribute, with $+$ for the row cut and $-$ for the column cut. In particular $|c|\le3H$.
\end{corollary}

\begin{proof}
By \cref{lem:rowcut}, a nonzero term with grades $r-c$ and $c$ has $c\ge\wt m-H$ and $r-c\ge\wt m-H$, that is, $\wt m-H\le c\le r-\wt m+H$. This range is empty unless $\wt m\le H+r/2$, and since $\wt m\ge0$ and $|r|\le2H$ it lies in $[-H,3H]$. Taking $r=k$ gives the row cut. By \cref{lem:symmetry}, $\Pi_k(x,y,u,v)=\Pi_{-k}(x,u,y,v)$, whose views have the same weights, and taking $r=-k$ there gives the column cut.
\end{proof}

Return to the example with all four encoded bits equal to $1$, where $H=2$ and $\Pi_2=-1$; we list only the grades that contribute.
\begin{itemize}[itemsep=1pt]
\item Across the row cut, both upper sources cross downward: $y$ copies type~$0$ and $x$ steps to a type $\tau$ with $\wt m=1+(\tau+1)=\tau+2\le H+k/2=3$. For $\tau=0$, the upper side counts $1$ at grade~$0$ and $-1$ at grade~$2$, while the lower side counts $2$ at grade~$0$ (since the two requests of $m_\downarrow$ reach $u$ and $v$ in either order), giving $(-1)\cdot2=-2$ at $c=0$. For $\tau=1$, the upper side counts $1$ at grade~$1$ and only $v$ can receive type~$1$, so the lower side counts $1$ at grade~$1$, giving $1\cdot1=1$ at $c=1$ (a type absent from every corner still contributes).
\item Across the column cut, $\wt m\le1$ and each column holds one source and one target, so $m$ is empty. In the transposed rectangle, the left column counts $-1$ at grade~$-2$ (via its detour) and the right column counts $1$ at grade~$0$, giving $(-1)\cdot1=-1$ at $c=0$.
\end{itemize}
Split by $c$, the two cuts contribute
\[
\begin{array}{lccc}
 & c=0 & c=1 & \text{total}\\\hline
\text{row cut} & -2 & 1 & -1\\
\text{column cut} & -1 & 0 & -1
\end{array}
\]
Both give $\Pi_2=-1$, but the column cut at $c=0$ together with the row cut at $c=1$ would give $0$. A merge must keep one cut for all the splits.

\subsection{Computing the factors}

A table entry of a merged clique needs the factors $\Nup$ and $\Ndown$ only at single grades. They are signed counts of half-routings, and a balanced weight-halving recursion computes them in small space.

\begin{lemma}\label{lem:transport}
Let $W=\wt x+\wt y+\wt m$. Suppose read-only access is available to the sorted lists of nonzero type-multiplicity pairs of $x$, $y$ and $m$, with each query using space $Q$ (reused between queries). For every integer $c$, the signed count $\Nup_c(x,y;m)$ is the value of a formula with $\ell$-cost $O\bigl(\sqrt W+(\ell+\log(W+2))\log(W+2)\bigr)$ for every $\ell\ge1$, which is $O(\sqrt W+\log^2(W+2)+Q)$-explicit. The same holds for $\Ndown_c(u,v;m)$, with $W=\wt u+\wt v+\wt m$.
\end{lemma}

The idea is to split the half-routings by weight rather than by count. By definition, $\Nup_c(x,y;m)$ is the signed count of grade-$c$ upper half-routings from the sources in $\out_x$, $\out_y$ and $m_\uparrow$ to the targets in $\inn_x$, $\inn_y$ and $m_\downarrow$. Splitting $r$ sources at their midpoint $r/2$ (as in Savitch's theorem) would store an $O(\sqrt W)$-bit target multiset at each of $O(\log W)$ levels, costing $O(\sqrt W\log W)$ bits, which is too much at the bottom of the clique recursion (where $\sqrt W=\Theta(F)$). Instead, we split at the first source where the running weight of the sources and their targets reaches $W/2$. The two halves share only the targets used by the first half, and the weight halves at every level, so the code lengths form a geometric series summing to $O(\sqrt W)$. The full proof is in \cref{app:proofs}.

\section{Halving node names}\label{sec:halving}

Each piece of a crossing factors across either cut. Given the grades, a merge chooses one cut for the whole clique and packs the messages into a smaller clique, so that the step can be repeated. Each step takes a clique $\mathcal C$ with even name length $h$ and rewrites its value as
\[
Z(\mathcal C)=\sum_\iota Z(\mathcal C_\iota),\qquad\frac{\Phi(\mathcal C_\iota)}{h/2}\le\frac{\Phi(\mathcal C)}h,
\]
where $\iota$ chooses a piece and a split in every rectangle, and each $\mathcal C_\iota$ has name length $h/2$. Repeating the step $\log h_*$ times leaves two nodes, and the potential then bounds the indices on every path of the unfolded formula.

\subsection{One merge}\label{sec:merge}

A merge expands the crossing of every rectangle into pieces, chooses one cut for the whole grid, collects what two rows or two columns share into a bundle, and packs each bundle into one label, so that the result is again a clique.

Let $\mathcal C$ be a clique with even name length $h\ge2$, and put $g=2^{h/2}$, so that $q=g^2$. Split every name into halves and write the node as $(A,B)$, with row $A$ and column $B$ in $\{0,1\}^{h/2}$; names are ordered lexicographically, so the row comes first. A pair of nodes in the same row is horizontal, and a pair in the same column is vertical. Every other pair is a diagonal of a unique rectangle $R=\{A,A'\}\times\{B,B'\}$, with $A<A'$, $B<B'$ and corners
\[
x=(A,B),\qquad y=(A,B'),\qquad u=(A',B),\qquad v=(A',B').
\]
Seen from its corners, each diagonal label gives the views of \cref{sec:pieces}, and $H_R$ is the sum of the budgets of the two diagonals.

Give each endpoint its own copy of each label. Then $Z(\mathcal C)$ is the sum over all copies of $\prod_vT_v$ times an equality test for every pair, and the tests on the two diagonals of a rectangle multiply to its crossing. Every copy has the weight of its pair's budget, so by \cref{lem:atone} the crossing of $R$ is the sum of its pieces $\Pi_{k_R}$ over even grades $k_R$ with $|k_R|\le2H_R$, and expanding the product over the rectangles writes $Z(\mathcal C)$ as a sum over the grades of all rectangles.

A merge fixes these grades and chooses one cut for the whole grid before summing over the splits $c_R$ of \cref{cor:cuts}, $|c_R|\le3H_R$, because the two cuts agree only after that sum (see the example after \cref{cor:cuts}). We write $\iota$ for a choice of all the grades and splits. Including the splits $c_R$ in $\iota$ rather than in the shared bundles keeps them out of the weight budgets, so they do not disturb the halving of the potential, at a cost of only $O(q_*^2\log s)=o(F)$ bits in the downward index.

Take the row cut in every rectangle. The horizontal tests stay inside their rows. Each vertical test of budget $a$ compares copies $p,p'$ in two different rows and factors through a shared label $\lambda$ of weight $a$:
\[
[p=p']=\sum_{\lambda\in\Lambda(a)}[p=\lambda][p'=\lambda].
\]
In each rectangle $R$, the piece $\Pi_{k_R}$ factors through a shared message $m_R$ of weight at most $H_R+k_R/2$ (\cref{cor:cuts}). Together, two rows $A<A'$ share a bundle $b_{A,A'}$ consisting of one label for each of their $g$ vertical pairs and one message for each of their $\binom g2$ rectangles. The bundle is allowed if every vertical label has its pair's budget and every message $m_R$ has weight at most $H_R+k_R/2$.

Once the grades, splits and bundles are fixed, every remaining factor depends only on the copies held in a single row. Write $b_A$ for the bundles incident to row $A$. The contribution of row $A$ is
\begin{equation}\label{eq:table}
T_A(b_A)=\sum_{\text{copies in row }A}\ \prod_BT_{(A,B)}\cdot\prod_{\text{horizontal}}[\text{copies agree}]\cdot\prod_{\text{vertical}}[\text{copy}=\lambda]\cdot\prod_R N_R,
\end{equation}
where the sum runs over the copies held in row $A$, each in the label set of its pair, and each table $T_{(A,B)}$ is evaluated at the copies held by its node. Each vertical test compares a copy with the corresponding vertical label $\lambda$ from $b_A$. There is one factor $N_R$ for each rectangle with $A$ among its rows, taking its message $m_R$ from $b_A$ and its corner views from the copies: it is $\Nup_{k_R-c_R}(x,y;m_R)$ if $A$ is the upper row and $\Ndown_{c_R}(u,v;m_R)$ if $A$ is the lower one. Summing the copies row by row, the part of $Z(\mathcal C)$ with choice $\iota$ is
\begin{equation}\label{eq:rowsum}
\sum_{(b_{A,A'})_{A<A'}}\ \prod_A T_A(b_A),
\end{equation}
over allowed bundles, where $T_A$ depends on $\iota$ as well. This is already the value of a clique on the rows, except that two rows share a bundle where a clique's nodes share a single label. The column cut gives the same with rows and columns exchanged: two columns $B<B'$ share the labels of their horizontal pairs and messages of weight at most $H_R-k_R/2$ (directed from $B$ to $B'$), and $N_R$ is $\Nup_{-k_R-c_R}(x,u;m_R)$ in the left column and $\Ndown_{c_R}(y,v;m_R)$ in the right.

To repeat the construction, we pack each bundle into one label. Packing interleaves $L$ multisets of total weight $W$ into one multiset of weight at most $LW$, so its code has $O(\sqrt{LW})$ bits, matching the Cauchy--Schwarz bound for $L$ separate codes; sending one message per rectangle cuts $L$ nearly in half. Put $L=1+g+\binom g2$, one residue modulo $L$ for each entry and the residue $0$ for padding. Number the entries of $b_{A,A'}$ by $1,\dots,L-1$, first the vertical pairs by their columns and then the rectangles by their pairs of columns. A request of type $i$ in entry number $j$ becomes a request of type $Li+j$, in the same direction, of weight
\begin{equation}\label{eq:pack}
Li+j+1\le L(i+1).
\end{equation}
Each entry of the bundle is a label, a pair of downward and upward multisets; the packed label collects all downward multisets into its first multiset, all upward multisets into its second, and pads the first with requests of type $0$ up to the budget. A label is valid if its only requests of type divisible by $L$ are the padding, of type $0$ in the first multiset. It is unpacked by removing the padding and dividing every other type by $L$, with the type $i$ as quotient and the entry number as remainder, so the valid labels of a given weight correspond one-to-one to the bundles whose packed requests weigh at most that weight. By~\eqref{eq:pack}, the row and column budgets
\begin{align*}
a^\row_{A,A'}&=L\Bigl(\sum_Ba_{(A,B),(A',B)}+\sum_{B<B'}\bigl(H_R+k_R/2\bigr)\Bigr),\\
a^\col_{B,B'}&=L\Bigl(\sum_Aa_{(A,B),(A,B')}+\sum_{A<A'}\bigl(H_R-k_R/2\bigr)\Bigr)
\end{align*}
leave room for every allowed bundle, and they depend only on the grades.

We orient the whole clique by rows or by columns, whichever gives the smaller potential. In the one-bit crossing of \cref{sec:pieces}, only one orientation halves the potential. Take a $2\times2$ grid with a one-bit label on each diagonal and budget zero on the sides, so that $H=2$ and the potential is $(4-1)^2(1+1)=18$. At grade $2$ the row message has budget~$3$ and the column message budget~$1$. Packing uses $L=4$, so the row merge gives potential $12$ and the column merge $4$, and only the column merge gets below $9$. At grade $-2$ the budgets swap. The next lemma shows that for all grades one of the two merges halves the potential.

\begin{lemma}\label{lem:energy}
For every choice $\iota$, let $\Phi_\row$ and $\Phi_\col$ be the potentials of cliques with name length $h/2$ and the budgets $a^\row$ and $a^\col$. Then $\Phi_\row+\Phi_\col\le \Phi(\mathcal C)$.
\end{lemma}

\begin{proof}
A clique with name length $h/2$ has $g$ nodes. Every vertical pair and every rectangle has a unique pair of rows, and every horizontal pair and every rectangle a unique pair of columns, so
\[
\Phi_\row+\Phi_\col=(g-1)^2L\Bigl(\sum_{\text{horizontal}}a+\sum_{\text{vertical}}a+\sum_R2H_R\Bigr)\le(g-1)^2\cdot2L\sum_{\{u,v\}}a_{uv},
\]
because every pair of nodes is horizontal, vertical, or a diagonal of a unique rectangle. Finally $2L=g^2+g+2\le(g+1)^2$, and $(g-1)^2(g+1)^2=(q-1)^2$.
\end{proof}

Without pieces, two rows would share their $g$ vertical labels and both diagonal labels of each of their $\binom g2$ rectangles, packing would use $g^2+1$ residues, and the same calculation would give only $\Phi_\row+\Phi_\col\le2\Phi$. With pieces, each rectangle sends one message in place of its two labels, which halves the packing factor asymptotically while the budgets of the two orientations still add to $2H_R$. Using $(q-1)^2$ rather than $q^2$ in $\Phi$ ensures that $(q-1)^2=(g-1)^2(g+1)^2$ absorbs the lower-order terms of $2L=g^2+g+2$ down to $g=2$, with no factor lost at any of the $\log\log s$ merges.

Now fix $\iota$ and build the merged tables. The row clique $\mathcal C^\row_\iota$ has the rows as nodes, name length $h/2$ and budgets $a^\row$. Its table at row $A$ is $0$ if one of its labels is invalid. Otherwise it is $T_A$ at the bundles unpacked from its labels, with every factor $N_R$ multiplied by the weight test $[\wt m_R\le H_R+k_R/2]$. On allowed bundles this is $T_A$, and on the others it vanishes, because a vertical label of the wrong weight fails its test against every copy and a heavier message fails its weight test. The weight tests also bound the weights passed to \cref{lem:transport}. The column clique $\mathcal C^\col_\iota$ is built in the same way from the column cut.

\begin{lemma}\label{lem:merge}
Let $\mathcal C$ be a clique with even name length $h\ge2$. Choose an orientation, $\row$ or $\col$, for every list of grades, and let $\mathcal C_\iota$ be $\mathcal C^\row_\iota$ or $\mathcal C^\col_\iota$ according to the orientation chosen for the grades of $\iota$. Then
\[
Z(\mathcal C)=\sum_\iota Z(\mathcal C_\iota).
\]
An entry of a table of $\mathcal C_\iota$ is a sum, over the copies held in one row or column, of a product of entries of tables of $\mathcal C$, equality tests, weight tests, and signed counts $\Nup_c$ and $\Ndown_c$.
\end{lemma}

\begin{proof}
Fix grades with orientation $\row$, and splits that complete them to a choice $\iota$. A term of $Z(\mathcal C^\row_\iota)$ assigns a label to every pair of rows, and its tables vanish unless every label is valid and unpacks to an allowed bundle. On these labels unpacking is a bijection onto the allowed bundles, and the tables are the factors $T_A$. Thus $Z(\mathcal C^\row_\iota)$ equals the sum~\eqref{eq:rowsum}, and summing over the splits gives the part of $Z(\mathcal C)$ with these grades. Grades with orientation $\col$ are handled in the same way with the column cut, and summing over all grades gives $Z(\mathcal C)$.
\end{proof}

The two candidate potentials depend only on the grades and the parent budgets, so the cheaper orientation is known before the splits, as \cref{lem:merge} requires. Choosing it, \cref{lem:energy} gives
\[
\Phi(\mathcal C_\iota)\le\tfrac12\Phi(\mathcal C),\qquad\text{hence}\qquad\frac{\Phi(\mathcal C_\iota)}{h/2}\le\frac{\Phi(\mathcal C)}h.
\]

\subsection{Unfolding the recursion}\label{sec:formula}

We start from the clique $\mathcal C_0$ of \cref{lem:top} and apply \cref{lem:merge} with name lengths $h_*,h_*/2,\dots,2$, choosing for each list of grades the orientation of smaller potential, and the rows in case of a tie. Put $\Phi_*=\Phi(\mathcal C_0)$. Every budget of every clique below is at most its potential, and so at most $\Phi_*$, since the potential only decreases (\cref{lem:energy}). Every grade and split is an integer of absolute value at most $6\Phi_*$, which we write in a field of fixed length $O(\log s)$; since $\Phi_*\le s^3$ for sufficiently large $s$ by \cref{lem:top}(a), fields of $3\lceil\log s\rceil+5$ bits suffice.

The recursion unfolds into a formula in the sense of \cref{def:formula}, whose sums over labels are indexed by the codes of \cref{lem:codes}. Its nodes are as follows.
\begin{itemize}[itemsep=1pt]
\item The value of a clique with name length $h\ge2$ is a sum node over the choices $\iota$, written as two fields for each rectangle in a fixed order. The child for $\iota$ is the formula for the value of $\mathcal C_\iota$, and strings that name no choice lead to the leaf $0$.
\item The value of a clique with name length $1$, which has two nodes and one pair, is a sum node over the code of the label of that pair (\cref{lem:codes}), above a product node over its two nodes, whose children are the formulas for the two table entries. Strings that are not codes of labels of the right weight lead to the leaf $0$.
\item An entry of a table of a clique produced by a merge is the leaf $0$ if one of its labels is not valid. Otherwise it is a sum node over the codes of the copies held in its row or column above a product node over the factors of~\eqref{eq:table}, with $1$ at unused indices; strings that are not codes of labels of the right weights lead to the leaf $0$. The copies are listed by the nodes that hold them and then by their partners, and the factors in a fixed order. A factor is the formula for an entry of a table of the parent clique, at the copies held by its node; a leaf, for an equality test; or, for a factor $N_R$, the leaf $0$ if the message fails the weight test and otherwise the formula of \cref{lem:transport} for the signed count.
\item An entry of a table of $\mathcal C_0$ is a product node whose children are leaves, as in \cref{lem:top}(b).
\end{itemize}
By \cref{lem:merge,lem:top}, the root has value $Z(G)$. A table entry refers only to entries of the parent clique. Every root-to-leaf path therefore descends through the choices of pieces, sums over the final label, and climbs back through one chain of table entries, possibly entering the recursion of \cref{lem:transport}.

\subsection{Index lengths along a path}\label{sec:indexlengths}

Although the potential bounds each label individually, the evaluator holds indices from several levels at once, so we now bound the total cost along any root-to-leaf path.

\begin{lemma}\label{lem:paths}
Put $F=s/\sqrt{h_*}$. Every clique with name length $h$ in the formula has potential at most $\Phi_*h/h_*$, and for every $\ell=O(\log s)$ the formula has $\ell$-cost $O(F)$.
\end{lemma}

\begin{proof}
The bound on the potential follows from $\Phi(\mathcal C')/(h/2)\le\Phi(\mathcal C)/h$ at every merge, by induction from $\mathcal C_0$. With $\Phi_*=O(s^2)$ it gives $\sqrt\Phi=O(F\sqrt h)$ at name length $h$, and every budget is at most $\Phi/(q-1)^2$.

The downward phase of a path has one sum node over the choices for each name length $h=h_*,\dots,2$. There are fewer than $q^2\le q_*^2$ rectangles, each with two fields of $O(\log s)$ bits, so these indices have $O(q_*^2\log s\log h_*)$ bits together, which is $o(F)$ because $q_*^2\le s^{2/3}$. The sum node at name length $1$ ranges over the codes of one label of weight $\Phi\le\Phi_*/h_*$, of $O(\sqrt{\Phi_*/h_*})=O(F)$ bits.

In the upward phase, a table entry of a clique produced from a parent with name length $h\ge2$ sums over the copies held in one row or column of the parent. That row or column has $g=2^{h/2}$ old nodes and fewer than $g^3$ copies. Each pair holds at most two of these copies, so their budgets add up to at most $2\Phi/(q-1)^2\le8\Phi/q^2$, and by \cref{lem:codes} and Cauchy--Schwarz the index has at most
\[
30\sqrt{g^3\cdot8\Phi/q^2}=O\bigl(\sqrt\Phi\,2^{-h/4}\bigr)=O\Bigl(\frac Fh\Bigr)
\]
bits, because $h^{3/2}2^{-h/4}$ is bounded. At most one such entry is open for each power of two $h$ with $2\le h\le h_*$, and $\sum_h1/h<1$ over these $h$, so together they have $O(F)$ bits.

Finally, the path may end in the recursion for a signed count $\Nup_c$ or $\Ndown_c$ inside a table entry from a parent with name length $h$. The weight test has then passed, so the weight in \cref{lem:transport} is $W\le H+\wt m\le3H\le24\Phi/q^2$, and the recursion adds $O(\sqrt W+\log^2s)=O(F)$ bits. The remaining charges (beyond the sum-node indices just bounded) are $\ell$ for every inner node and $\ell w$ for every product node of index length $w$. A path has $O(\log h_*)$ inner nodes outside the recursion and $O(\log s)$ inside it. The product nodes of the table entries have indices of $O(h)$ bits, totaling $O(\log s)$ over all name lengths, and those of the recursion have index length $2$. An entry of $\mathcal C_0$ has an index of $O(\log s)$ bits, since it has at most $s^{O(1)}$ factors (\cref{lem:top}(c)). Together these charges add $O(\ell\log s)=O(\log^2s)=o(F)$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:counting}}{the counting theorem}}

\Cref{lem:paths} bounds the evaluator's stack. To apply \cref{lem:formula}, we must also recover each addressed node in $O(F)$ space. Given an address, a deterministic machine follows it from the root and computes the budgets of the cliques along the path, the offsets of the codes of the copies and the orientations, which depend only on these budgets and the chosen grades. The leaves are evaluated with \cref{lem:codes,lem:top} and the packing map~\eqref{eq:pack}, and the signed counts with \cref{lem:transport}. The proof of the following lemma, in \cref{app:proofs}, keeps the budget arrays of the $O(\log h_*)$ cliques on the path and reads labels and messages inside packed labels on demand.

\begin{lemma}\label{lem:explicit}
The formula is $S$-explicit for some $S=O(F)$.
\end{lemma}

\begin{proof}[Proof of \cref{thm:counting}]
By \cref{def:access}, $0\le Z(G)<2^{s^{O(1)}}$, so bit $j$ of $Z(G)$ is $0$ once $j$ exceeds a polynomial in $s$, which the machine detects in space $O(\log s)$. For smaller $j$, take $\ell=O(\log s)$ such that $j$ and every index length of the formula are below $2^\ell$. By \cref{lem:paths,lem:explicit}, the formula has $\ell$-cost $O(F)$ and is $S$-explicit with $S=O(F)$; its leaves have absolute value at most $s^{O(1)}$, and the input has length $s^{O(1)}$. Hence \cref{lem:formula} computes bit $j$ in space $O(F)$ and time $2^{O(F)}$, where $F=O(s/\sqrt{\log s})$.
\end{proof}

\section{Counting classes and satisfiability}\label{sec:consequences}

Given bitwise access to an exact count, the simulator can test thresholds, parities, residues and equalities. Probabilistic acceptance counts choice strings of a fixed length, and the other classes below count computations.

A probabilistic machine is a nondeterministic machine that flips a fair coin at each step to choose its transition function. If all its computations halt within $\bar t$ steps, it accepts $x$ with probability $2^{-\bar t}$ times the number of accepting choice strings in $\{0,1\}^{\bar t}$. A language $\mathcal L$ is in $\PPTIME[t]$ if some probabilistic machine running in time $O(t)$ (whose computations all halt) accepts $x$ with probability strictly greater than $1/2$ if and only if $x\in\mathcal L$, and in $\BPTIME[t]$ if moreover its error probability is at most $1/3$ on every input.

A language $\mathcal L$ is in $\ParTIME[t]$, $\ModTIME[t]$ or $\CeqTIME[t]$ if, for some nondeterministic machine with running time $O(t)$ whose computations all halt, $x\in\mathcal L$ exactly when the number of accepting computations on $x$ is odd, nonzero modulo $r$, or equal to the number of rejecting ones, respectively. The five classes just defined are the time-bounded versions of $\mathsf{PP}$ and $\mathsf{BPP}$~\cite{Gil77}, $\oplus\mathsf P$~\cite{PZ83}, $\mathsf{Mod}_r\mathsf P$~\cite{BG92} and $\mathsf C_=\mathsf P$~\cite{Wag86}.

\begin{theorem}\label{thm:counting-classes}
For every $t(n)\ge n$, $\PPTIME[t]\subseteq\DSPACE[t/\sqrt{\log t}\,]$, and hence $\BPTIME[t]\subseteq\DSPACE[t/\sqrt{\log t}\,]$. The same holds for $\CeqTIME[t]$, $\ParTIME[t]$ and $\ModTIME[t]$ for fixed $r$. The simulating machines run in time $2^{O(t/\sqrt{\log t})}$.
\end{theorem}

\begin{proof}
Find, as in the proof of \cref{thm:transfer}, the first time bound $T$ at which no computation is running at step $\bar T$. Let $N_{\mathrm{ch}}$ be the number of accepting choice strings of length $\bar T$, and $N_{\acc}$ and $N_{\mathrm{rej}}$ the numbers of accepting and rejecting computations. The rejecting computations of $\mathcal M$ are the accepting ones of $\mathcal M$ with its accepting and rejecting states exchanged, so by \cref{lem:block}(c,d) each of the three counts is a sum, over the strings $\pi$ of $|\pi|=O(T/\log T)$ bits, of network values, and each is at most $2^{2T}$.

A bit of such a sum is computed from the bits of its summands one binary column at a time. At column $i$ the simulator adds bit $i$ of every summand to an incoming carry $\gamma_i$, outputs the parity, and passes on $\gamma_{i+1}=\lfloor(\sum_\pi\mathrm{bit}_i+\gamma_i)/2\rfloor$. Since $\gamma_0=0$ and $\gamma_{i+1}\le(2^{|\pi|}+\gamma_i)/2$, every carry is at most $2^{|\pi|}$. The current string, column and carry therefore take $O(T/\log T)$ bits beyond the space of \cref{thm:counting}.

For $\PPTIME$ (and $\BPTIME$), the machine tests $N_{\mathrm{ch}}>2^{\bar T-1}$ by scanning the bits of $N_{\mathrm{ch}}$ from the top. For $\ParTIME$, it reads bit~$0$ of $N_{\acc}$. For $\ModTIME$, it tests $N_{\acc}\not\equiv0\pmod r$ by accumulating the residue from the highest of the $2T$ bits down in $O(\log r)$ bits of state. For $\CeqTIME$, it compares $N_{\acc}$ and $N_{\mathrm{rej}}$ bit by bit. Together with the schedule loop and the carry, each decision runs in space $O(T/\sqrt{\log T})$ and time $2^{O(T/\sqrt{\log T})}$, where $T=O(t(|x|))$.
\end{proof}

\Cref{thm:counting} also gives a small-space version of the counting algorithms of~\cite{Ope26,Ant26}.

\begin{corollary}\label{cor:3sat}
Given a $3$-CNF formula with $m\ge2$ clauses over variables $1,\dots,n$, each occurring in at least one clause, the number of its satisfying assignments can be computed in space $O(m/\sqrt{\log m})$ and time $2^{O(m/\sqrt{\log m})}$.
\end{corollary}

\begin{proof}
Put a vertex at every clause and a vertex at every occurrence of a variable. Join each occurrence to its clause, and join the occurrences of each variable in a path, in the order of the formula. An occurrence vertex requires the bits on all its edges to agree, and a clause vertex tests its clause, reading each literal, with its sign, from the edge to its occurrence. On each path a single truth value then fixes all the bits, so the satisfying assignments correspond one-to-one to the contributing edge assignments, because every variable occurs.

There are at most $3m$ edges to clauses and at most $3m$ edges on paths, every degree is at most $3$, and every function is $0/1$. Since $n\le3m$, the formula has a description of length $O(m\log m)$, and the incidences and functions are found by scans with counters of $O(\log m)$ bits. These networks therefore have logspace access at size $s=6m$, and \cref{thm:counting} computes every bit of the count.
\end{proof}

\section{Limits and open problems}\label{sec:discussion}

Our simulation computes exact counts, so a stronger space bound would count faster. By \cref{cor:3sat}, evaluating networks with logspace access in space $D(s)\ge\log s$ counts the satisfying assignments of $3$-CNF formulas with $m$ clauses in time $2^{O(D(O(m)))}$. Improving the space bound to $D(s)=s/\log s$ or $s^{1-\varepsilon}$ would therefore improve the known $2^{O(m/\sqrt{\log m})}$ bound~\cite{Ope26,Ant26}. Williams's simulation of deterministic time follows a single computation and saves a polynomial factor in space~\cite{Wil25}. A nondeterministic machine has many computations, and we follow them all by counting. This ties our space bound to the speed of counting and also places $\PPTIME[t]$ in the same space as $\NTIME[t]$ (\cref{thm:counting-classes}).

Without signed cancellation, decomposing crossings into polynomially many pieces gives no saving at leading order. As in~\cite{Ant26}, a function $f$ factors through $e$ bits if $f(z,z')=\sum_{\theta\in\{0,1\}^e}g(z,\theta)h(z',\theta)$ for integer-valued functions $g,h$, and over OR and AND if the same holds with $\bigvee$ and $\wedge$ for Boolean-valued ones. Write $r_i$ and $c_i$ for the numbers of bits through which a piece $\Pi_i$ of the crossing of two strings factors row-wise and column-wise.

\begin{proposition}\label{prop:boolean}
Let $\Pi_1,\dots,\Pi_N\colon(\{0,1\}^b)^4\to\{0,1\}$ satisfy $\bigvee_i\Pi_i=[x=v][y=u]$, and let each $\Pi_i$ factor over OR and AND through $r_i$ bits row-wise and $c_i$ bits column-wise. Then $r_i+c_i\ge4b-2\log N$ for some $i$.
\end{proposition}

\begin{proof}
Each $\Pi_i$ is at most the crossing, so in both directions it is a partial permutation matrix, and some $\Pi_i$ has at least $2^{2b}/N$ ones. A factorization through $e$ bits covers the ones of $\Pi_i$ by $2^e$ rectangles of ones of $\Pi_i$, and by the standard fooling-set argument~\cite{KN97} such a rectangle contains at most one nonzero entry of a partial permutation matrix. Hence $2^{r_i}$ and $2^{c_i}$ are at least $2^{2b}/N$.
\end{proof}

Because our encoding represents a $b$-bit string with weight $b(b+1)/2=\Theta(b^2)$ and codes a label of weight $W$ in $O(\sqrt W)$ bits (\cref{lem:codes}), weight budgets scale as squared bit widths. For two $b$-bit diagonals, the crossing has total squared bit width $2b^2$, whereas for $\log N=o(b)$ some Boolean piece has $r_i^2+c_i^2\ge\frac12(r_i+c_i)^2\ge8b^2-o(b^2)$, four times as much. By contrast, the row- and column-cut budgets of our signed pieces sum to $2H$, twice the weight of the crossing. Over the integers, the corresponding factor~$2$ on squared bit widths is optimal even when one diagonal is empty, since both cuts then separate the remaining corners $x$ and $v$.

\begin{proposition}\label{prop:barrier}
Let $\Pi_1,\dots,\Pi_N\colon\{0,1\}^a\times\{0,1\}^a\to\Z$ satisfy $\sum_i\Pi_i(x,v)=[x=v]$, and let each $\Pi_i$ factor across the cut separating $x$ from $v$ through $r_i$ bits (row-wise) and through $c_i$ bits (column-wise). Then $\min(r_i,c_i)\ge a-\log N$ for some $i$.
\end{proposition}

\begin{proof}
Both cuts separate $x$ from $v$, and any function that factors through $e$ bits has rank at most $2^e$ over $\mathbb Q$. The ranks of the $\Pi_i$ sum to at least the rank $2^a$ of the equality matrix, so some $\Pi_i$ has rank at least $2^a/N$, whence $2^{r_i}\ge2^a/N$ and $2^{c_i}\ge2^a/N$.
\end{proof}

For $\log N=o(a)$, some piece passes nearly all $a$ bits through each cut, so its squared widths sum to at least $2a^2-o(a^2)$, twice that of the crossing to leading order. Thus polynomially many pieces cannot keep their squared widths within a factor below $2$ of the crossing's for every rectangle shape.

The barrier concerns pieces that are narrow for every shape of rectangle. In Anthropic's equal-width recursion~\cite{Ant26} the condition is $r_i+c_i\le4\alpha b+O(\log b)$. Restricting $y=u=0^b$ and applying \cref{prop:barrier} gives only $\alpha\ge1/2$, while Anthropic's pieces have $\alpha=1/\sqrt2$. The barrier therefore leaves room for better equal-width pieces and different recursions, as well as for methods tailored to blocked computations or methods that follow single computations. Anthropic relates the question of better equal-width pieces to compositions of quadratic forms~\cite{Hur98,Sha00} and partition rank~\cite{Nas20}.

In our proof the square root has one source: a label of weight $W$ takes $O(\sqrt W)$ bits because $W$ has $\exp(\Theta(\sqrt W))$ partitions, and each merge gains the $\sqrt2$ factor that this square root gives when two codes become one. The same count appears in OpenAI's contraction, where recursive children are indexed by weighted multisets of modes~\cite[(D.15)]{Ope26}. Beating $\sqrt{\log t}$ by this route would need the recursion to stay within labels with shorter codes, or merges saving more than a factor of $\sqrt2$.

\begin{remark}[Relativization]\label{rem:relativize}
In the sense of Baker, Gill and Solovay~\cite{BGS75}, \cref{thm:main} and the separation of \cref{cor:sep}(i) do not relativize. Conventions for space-bounded oracle machines differ~\cite{LL76,RST84}; ours have a query tape that counts toward space. Let $\mathsf{BSA}$ be the set of strings $\langle\mathcal M\rangle\#x\#1^b$ such that $2^{|\langle\mathcal M\rangle|}\le b$ and the deterministic multitape machine $\mathcal M$ accepts $x$ in space $b$: each of its configurations on $x$ before it accepts (state, input head position in binary, visited work cells) has a description of at most $b$ bits. The padding lets $\langle\mathcal M\rangle$ be decoded in space $O(b)$. A machine with this oracle running in space $O(s(n))$, for $s(n)\ge\log n$, asks queries of length $O(s(n))$ and can answer each in space $O(s(n))$ without the oracle, so $\DSPACE^{\mathsf{BSA}}[s]=\DSPACE[s]$. One query decides any language in $\DSPACE[n]$ in linear time, and trying the choice strings one at a time gives $\NTIME^A[n]\subseteq\DSPACE^A[n]$ for every oracle $A$. Together, $\TIME^{\mathsf{BSA}}[n]=\NTIME^{\mathsf{BSA}}[n]=\DSPACE^{\mathsf{BSA}}[n]=\DSPACE[n]$. If \cref{thm:main} held relative to $\mathsf{BSA}$, then
\[\DSPACE[n]\subseteq\NTIME^{\mathsf{BSA}}[n]\subseteq\DSPACE^{\mathsf{BSA}}[n/\sqrt{\log n}]=\DSPACE[n/\sqrt{\log n}],\]
contradicting the space hierarchy theorem. The same argument with $\TIME^{\mathsf{BSA}}[n]$ shows that Hopcroft, Paul and Valiant's simulation does not relativize either: both proofs rely on the locality of multitape blocking, whereas an oracle answer depends on an entire query string at once.
\end{remark}

The most direct open problem is whether $\NTIME[t]\subseteq\DSPACE[t/\log t]$, matching Hopcroft, Paul and Valiant; even $t/(\log t)^{1/2+\delta}$ ($\delta>0$) would be new. Another is whether $\Sigma_2\TIME[t]\subseteq\DSPACE[o(t)]$. \Cref{lem:formula} bounds only space; an alternating-time evaluation of our formula would give $\NTIME[t]\subseteq\ATIME[t/\sqrt{\log t}]$ for random-access alternating machines, analogous to $\TIME[t]\subseteq\ATIME[t/\log t]$~\cite{DT85}, and we return to it in a later version.

\section*{Acknowledgments}
I thank my undergraduate advisor, Moshe Vardi, for introducing me to \#SAT and for his help along the way. I also thank the organizers of the ETH Repository, a community archive of preprints and notes on refuting the Exponential Time Hypothesis, for collecting this work.

\section*{AI methodology statement}\phantomsection\label{sec:ai}
This work began on October 26, 2026, after OpenAI's paper~\cite{Ope26} appeared, with my observation that such counting recursions can be evaluated in small deterministic space. The subsequent development was carried out jointly with Anthropic's Claude and OpenAI's ChatGPT: the models first helped me work through Anthropic's paper~\cite{Ant26}; I proposed simplifications that made the recursion and proof structure coherent; and the models contributed to exploring proof strategies (including the routing pieces of \cref{sec:pieces}), checking proofs, drafting exposition and writing the Lean formalization. I am responsible for all claims.

\appendix

\section{Deferred proofs}\label[appendix]{app:proofs}

\begin{proof}[Proof of \cref{lem:top}]
Set $K=q_*/2$ and split the nodes $\{0,1\}^{h_*}$ by their first bit into $K$ vertex groups and $K$ test groups. Listing the vertices of $G$ by name, let $\mathrm{pre}(v)$ be the number of ports of the vertices before $v$, set $D_0=\max\{1,\lceil2M/K\rceil\}$, and assign each vertex $v$ (isolated or not) to vertex group $\min\{K-1,\lfloor \mathrm{pre}(v)/D_0\rfloor\}$. A group $i<K-1$ consists of vertices with $iD_0\le \mathrm{pre}(v)<(i+1)D_0$, so its number of ports $d_i$ is at most $D_0+\Delta$, its last vertex having at most $\Delta$ ports; a nonempty last group starts at $\mathrm{pre}(v)\ge(K-1)D_0$, so $d_{K-1}\le2M-(K-1)D_0\le D_0$.

Now subdivide every edge of $G$ by a new vertex with the function $[z_1=z_2]$ of its two ports; every assignment of $G$ has exactly one consistent extension, so the value stays the same. For each unordered pair $\{i,j\}$ of vertex groups, including $i=j$, list the edges between groups $i$ and $j$ in the order of their names, and put the test of the edge in position $\nu\ge0$ of this list into test group $\nu\bmod K$. Each node of $\mathcal C_0$ is now a set of vertices of the subdivided network, every edge of which joins a vertex group to a test group. The width $b$ of the pair (vertex group $i$, test group $k$) is the number of half-edges between them, listed by edge name and, for an edge inside group $i$, by endpoint. This pair gets budget $b(b+1)/2$, and every other pair budget $0$. Each vertex-group table vanishes unless every incident label is $\mathrm{enc}(\theta)$ for a string $\theta$ of its pair's width, in which case it equals the product of $f_v$ over its vertices, with arguments read from those strings; each test-group table likewise vanishes unless its labels encode strings of the required widths, and otherwise equals the product of its equality tests. Neither has a sum, since every subdivided edge joins two groups. Since $\mathrm{enc}$ is injective and the two copies of each label agree, $Z(\mathcal C_0)=Z(G)$. This proves~(b).

For~(a), let $m_{ij}$ be the number of edges between vertex groups $i$ and $j$. The width between vertex group $i$ and a test group is at most
\[
\sum_{j\ne i}\Bigl\lceil\frac{m_{ij}}K\Bigr\rceil+2\Bigl\lceil\frac{m_{ii}}K\Bigr\rceil\le\frac{d_i}K+K+1\le\frac{2M}{K^2}+\frac{\Delta+1}K+K+2=:w_{\max},
\]
since $\sum_{j\ne i}m_{ij}+2m_{ii}=d_i$. At most $K^2$ budgets are nonzero, each at most $w_{\max}^2$, so $\Phi(\mathcal C_0)\le(q_*-1)^2K^2w_{\max}^2\le(2K^2w_{\max})^2=O\bigl((M+q_*\Delta+q_*^3)^2\bigr)$, which is $O(s^2)$ because $q_*^3\le s$.

For~(c), nested scans of $G$ with $O(\log s)$-bit counters compute $\mathrm{pre}(v)$, vertex groups, edge positions and half-edge counts on each pair (including parallel and intra-group edges). By \cref{lem:codes}, the machine checks whether a code represents $\mathrm{enc}(\theta)$ for a $b$-bit string $\theta$ and reads $\theta_\nu$.
\end{proof}

\begin{proof}[Proof of \cref{lem:transport}]
We treat $\Nup_c(x,y;m)$; the factor $\Ndown_c(u,v;m)$ is handled symmetrically. In an upper half-routing for $(x,y;m)$, list the sources (requests of $\out_x$, $\out_y$ or $m_\uparrow$) by kind, then type, then occurrence, and let the targets be the requests of $\inn_x$, $\inn_y$ or $m_\downarrow$. Sending a source $p$ of type $i$ to a target $p'$ of type $j$ is allowed according to their kinds:
\begin{itemize}[itemsep=1pt]
\item between kinds $x$ and $y$: a step counted negatively, with or without a detour;
\item between kind $x$ and the message: a step counted positively, with or without a detour;
\item between kind $y$ and the message: a copy of grade $0$ when $i=j$.
\end{itemize}
No transfer is allowed within the same kind. For an integer $e$, let $\omega_e(p,p')$ be the signed count of ways to send $p$ to $p'$ with grade $e$. The non-detour and detour grades differ by $2$, so at most one way has a given grade; hence $\omega_e(p,p')\in\{-1,0,1\}$, computable in space $O(\log(W+2))$. By~\eqref{eq:metric}, $d(i,j)+2\le(i+1)+(j+1)$, so $\omega_e(p,p')=0$ unless $|e|\le\wt p+\wt p'$. Then $\Nup_c(x,y;m)$ is the sum of $\prod_p\omega_{e_p}(p,\rho(p))$ over all maps $\rho$ from sources to targets hitting every target kind and type with its exact multiplicity, and over all grades $e_p$ summing to $c$.

For an interval $I$ of the list of sources and a multiset $\mathcal T$ of targets, let $N_c(I,\mathcal T)$ be the same sum restricted to them, and $W(I,\mathcal T)$ the total weight of $I$ and $\mathcal T$; so $N_c(I,\mathcal T)=0$ unless $|c|\le W(I,\mathcal T)$. Given a map $\rho$ for $(I,\mathcal T)$, scan $I$ in order, summing the weight of each source and its target, and let $p$ be the first source where this running sum reaches $W(I,\mathcal T)/2$. The sources before $p$ form an interval $I_1$, sent to a multiset $\mathcal T_1$ of targets, and those after it form $I_2$, sent to $\mathcal T_2=\mathcal T-\mathcal T_1-p'$, where $p'=\rho(p)$. Then $W(I_1,\mathcal T_1)<W(I,\mathcal T)/2$ and $W(I_2,\mathcal T_2)\le W(I,\mathcal T)/2$. Conversely, maps for $(I_1,\mathcal T_1)$ and $(I_2,\mathcal T_2)$ together with a target $p'$ for $p$ combine into exactly one map for $(I,\mathcal T)$ whose split point is $p$ precisely when
\[
W(I_1,\mathcal T_1)<W(I,\mathcal T)/2\le W(I_1,\mathcal T_1)+\wt p+\wt p'.\tag{$*$}
\]
Since targets of the same kind and type are interchangeable, $p'$ ranges over kinds and types with no multiplicity factor, giving
\[
N_c(I,\mathcal T)=\sum_{p,p',\mathcal T_1}[(*)]\sum_{c_1,c_0}N_{c_1}(I_1,\mathcal T_1)\,\omega_{c_0}(p,p')\,N_{c-c_1-c_0}(I_2,\mathcal T_2),
\]
with $N_c(\emptyset,\mathcal T)=[\mathcal T=\emptyset][c=0]$ and $|c_1|,|c_0|\le W(I,\mathcal T)$.

This recurrence gives a formula: at $(I,\mathcal T,c)$ of weight $W'$, put a sum node over $(p,p',\mathcal T_1,c_1,c_0)$ above a product node of index length $2$ with children for the two subproblems, $\omega_{c_0}(p,p')$ and $1$. Invalid tuples and $|c|>W'$ go to leaf $0$, and $I=\emptyset$ gives $[\mathcal T=\emptyset][c=0]$. The sum index takes $O(\log(W+2))$ bits for $p,p',c_1,c_0$ and $\mathrm{len}(W')$ bits per target kind in $\mathcal T_1$ (\cref{lem:codes}), totaling $O(\sqrt{W'}+\log(W+2))$ bits. Since the weight at least halves at each level and every nonempty subproblem has weight at least $1$, the depth is at most $\log(W+1)+2$, and the $\ell$-cost is at most
\[
\sum_{d=0}^{\lfloor\log(W+1)\rfloor+1}O\bigl(\sqrt{W/2^d}+\log(W+2)+\ell\bigr)=O\bigl(\sqrt W+(\ell+\log(W+2))\log(W+2)\bigr).
\]

An address machine follows the address from the root, keeping $I$ and a buffer with the code of $\mathcal T$ (encoded at the root from the sorted target lists of $x$, $y$ and $m$). At each step it streams $\mathcal T$ and $\mathcal T_1$ in parallel to check $\mathcal T_1+p'\le\mathcal T$ and~$(*)$. For the first subproblem it copies $\mathcal T_1$ into the buffer; for the second it writes $\mathcal T_2=\mathcal T-\mathcal T_1-p'$ into a second buffer in two synchronized passes (counting distinct types, then emitting gaps and multiplicities) and swaps them. Scanning the sorted lists of $x$, $y$ and $m$ with the buffers gives sources, weights and leaves, using $O(1)$ buffers of $O(\sqrt W+1)$ bits, $O(\log(W+2))$-bit counters and a reused $Q$-bit query workspace.
\end{proof}

\begin{proof}[Proof of \cref{lem:explicit}]
Following the address from the root, the machine keeps the budget array of every clique on the path (at most $q_*^2$ entries of $O(\log s)$ bits per clique, or $O(q_*^2\log s\log h_*)$ bits in all), reused by table entries, with $\mathcal C_0$'s budgets from \cref{lem:top}(c). At a choice sum node, it reads each rectangle's grade and split, checks parity and range, forms $a^\row$ and $a^\col$, and switches to the array of smaller potential; every sum-node index length then follows with $O(\log s)$-bit counters.

Along the upward chain of table entries, the machine stores no label copies, keeping only the current node name, the $O(\log s)$-bit offset of its incident labels, and the $O(\log h_*)$ offsets of downward choice blocks (for on-demand grades and splits). At the bottom clique this offset points to the final label; stepping to a parent advances it to that node's slice via prefix sums of $\mathrm{len}(a)$. Validity of a packed label $\tilde\lambda$ is checked by scanning its code (increasing distinct weights with multiplicities). To stream entry $j$'s sorted type-multiplicity list in either direction, it scans $\tilde\lambda$'s code, filters packed types congruent to $j\bmod L$ and inverts the order-preserving map $i\mapsto Li+j$ of~\eqref{eq:pack}, in space $O(\log s)$.

Using these streams, an equality test compares two lists entry by entry, a weight test sums $\mu(i)(i+1)$ along the stream, and a leaf of $\mathcal C_0$ is evaluated in space $O(\log s)$ by \cref{lem:top}(c). Inside the recursion for a signed count $\Nup_c$ or $\Ndown_c$, the machine runs the address machine of \cref{lem:transport} with query space $Q=O(\log s)$, supplying its sorted type-multiplicity lists from the views (via \cref{lem:codes}) and the unpacked message stream, in space $O(\sqrt W+\log^2s)=O(F)$ by the bound on $W$ in the proof of \cref{lem:paths}.

By \cref{lem:paths} every label budget is at most $\Phi/(q-1)^2\le\Phi_*/h_*$, so every code scanned has $O(F)$ bits and every address offset fits in $O(\log s)$ bits. Because $q_*^2\le s^{2/3}$, the budget arrays take $o(F)$ bits, so the total workspace is $O(F)$ and all subroutines halt.
\end{proof}

\begin{proof}[Proof of \cref{cor:sep}(iii)]
Let $\mathcal L=\mathcal L_S$ for $S(n)=n$, let $\mathcal M$ be a nondeterministic machine deciding $\mathcal L$ or its complement, with running time $T_{\mathcal M}(n)$, and put $T^*(n)=\max(T_{\mathcal M}(n),n)$. Combining \cref{thm:transfer,thm:counting} (and negating the output if $\mathcal M$ decides the complement) gives a deterministic machine deciding $\mathcal L$ in at most $a_1T^*(n)/\sqrt{\log T^*(n)}$ work cells on inputs of length $n$, for a constant $a_1$ and all large $n$. By \cref{lem:hierarchy} there is $a_2>0$ with $a_1T^*(n)/\sqrt{\log T^*(n)}>a_2n$ for all large $n$. Since $T^*(n)\ge n$, this gives $T^*(n)>(a_2/a_1)\,n\sqrt{\log n}$, which exceeds $n$ for large $n$, so $T^*(n)=T_{\mathcal M}(n)$.
\end{proof}

\section{The almost-everywhere space hierarchy theorem}\label[appendix]{app:hierarchy}

Encode deterministic machines as binary strings $\langle\mathcal M\rangle$ listing their states, so $\mathcal M$ has at most $|\langle\mathcal M\rangle|$ states. On input $w$ of length $n$, $\mathcal D$ rejects unless $w=\langle\mathcal M\rangle10^j$ for a machine $\mathcal M$ and $j\ge0$. It marks $S(n)$ cells per work tape and $C_0S(n)$ cells on a counter tape, where $C_0=3+\lceil\log|\Sigma|\rceil$ for $\mathcal D$'s work alphabet $\Sigma$, rejects if $|\langle\mathcal M\rangle|>S(n)$, and otherwise simulates $\mathcal M$ on $w$. It keeps $\mathcal M$'s state and $\langle\mathcal M\rangle$ on work tapes and simulates $\mathcal M$'s work tapes (with head marks) on tracks of one work tape using $c_{\mathcal M}$ cells per cell of $\mathcal M$, where $c_{\mathcal M}$ depends only on $\mathcal M$'s tapes and alphabet. Using its own input head for $\mathcal M$, $\mathcal D$ rejects if the simulated tapes leave the marked cells or the counter overflows; if $\mathcal M$ halts, $\mathcal D$ accepts if and only if $\mathcal M$ rejects, so $\mathcal L_S=\mathcal L(\mathcal D)\in\DSPACE[S]$.

While the simulated tapes fit, a configuration of $\mathcal M$ on $w$ is determined by its state, input head position and marked cells (with head marks). Since $|\langle\mathcal M\rangle|\le S(n)$ and $\log n\le S(n)$, for $n>4$ there are at most $|\langle\mathcal M\rangle|(n+2)|\Sigma|^{S(n)}\le2^{S(n)}\cdot2^{S(n)+2}\cdot|\Sigma|^{S(n)}<2^{C_0S(n)}$ configurations.

Now let $\mathcal M$ decide $\mathcal L_S$, let $n>\max(|\langle\mathcal M\rangle|,4)$, and suppose $\mathcal M$ visits at most $S(n)/c_{\mathcal M}$ work cells on all inputs of length $n$. On $w=\langle\mathcal M\rangle10^{n-|\langle\mathcal M\rangle|-1}$ the simulated tapes fit, and the simulation finishes before the counter overflows because a halting deterministic computation never repeats a configuration. Then $\mathcal D$ answers opposite to $\mathcal M$ on $w$, a contradiction; hence $c=1/c_{\mathcal M}$ works.

\end{document}